\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=29mm,headheight=15pt]{geometry}
\usepackage[hidelinks,unicode]{hyperref}
\hypersetup{pdfauthor={Pengcheng Chen},pdftitle={Endpoint Laws for Alternating Prefix Constraints on Poisson--Dirichlet Partitions}}
\newtheorem{thm}{Theorem}
\newtheorem{prop}{Proposition}
\newtheorem{lem}{Lemma}
\newtheorem{cor}{Corollary}
\newcommand{\e}{\mathrm{e}}
\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\Prob}{\mathbb{P}}

\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:#1}}
\allowdisplaybreaks[2]
\title{\bfseries Endpoint Laws for Alternating Prefix Constraints on Poisson--Dirichlet Partitions}
\author{Pengcheng Chen}
\date{January 1, 2027}
\newcommand{\PD}{\mathrm{PD}}
\newcommand{\EE}{\mathsf E}
\newcommand{\OO}{\mathsf O}
\newcommand{\LL}{\mathcal L}
\newcommand{\UU}{\mathcal U}
\newcommand{\mass}[1]{\lVert #1\rVert}
\begin{document}
\maketitle
\begin{abstract}
Let $(p_i)$ be a ranked Poisson--Dirichlet partition of parameter one.
For $b>1$ we bound the prefix sum before position $i$ plus $(b+1)p_i$ by $1/(1-r)$ at every odd position, or at every even position with $bp_1\le1/(1-r)$.
The two probabilities have the same exponent $\alpha(b)$ as $r\downarrow0$.
We give both leading constants and a power saving for each fixed $b$.
The exponent is real analytic and strictly increasing. A return equation selects it from two classical advanced differential equations.
Removing the bound on $p_1$ in the even rule changes the exponent to $\min(1,\alpha(b))$, with a logarithmic factor at the transition.
For each integer $m\ge1$, the coefficient of $r^{\alpha(b)}$ in the unrestricted even expansion vanishes at exactly one threshold with $m<\alpha(b)<m+1$.
At $b=2$ the two constrained probabilities are asymptotic to $Kr^2$ and $2Kr^2$, where $K=(1-\e^{-\gamma}-\e^{-2\gamma}/4)^{-1}$.
The unrestricted even probability then begins with $2\e^\gamma(\E p_1)r+Kr^2\log(1/r)$.
We also compute the finite quadratic term. A single-threshold version gives an asymptotic with a relative power saving for the generalized Dickman function $\rho_a$ of Sarajian and Weingartner at every fixed $a>0$, including parameters in $(0,1)$ for which their general estimate gives only the order of magnitude.
\end{abstract}

\section{Three prefix constraints}\label{sec:intro}
Let $p_1>p_2>\cdots$ be the ranked parts of a Poisson--Dirichlet partition of parameter one, written $\PD(1)$ or $\PD(0,1)$ in two-parameter notation.
For a fixed real $b>1$, put
\[
 L_i^{(b)}=\sum_{j<i}p_j+(b+1)p_i,\qquad
 B_o=\sup_{i\ {\rm odd}}L_i^{(b)},\quad
 B_e=\sup_{i\ {\rm even}}L_i^{(b)},\quad
 B_-=\max(bp_1,B_e).
\]
All three statistics lie in $[1,b+1]$, since $L_i^{(b)}\to1$.
For $0<r<1$ write
\[
 H_b(r)=\Prob(B_o\le(1-r)^{-1}),\quad
 G_b(r)=\Prob(B_-\le(1-r)^{-1}),\quad
 J_b(r)=\Prob(B_e\le(1-r)^{-1}).
\]
At $r=1$ define all three probabilities to be 1.
We study the small probabilities at $r\downarrow0$.

The distinction between the two even events comes from the linear sieve.
For example let $d=q_1\cdots q_k>1$ be squarefree, with primes in decreasing order, and use the finite partition $p_i=\log q_i/\log d$, padded by zeros.
For $D\ge d$ the upper linear sieve support in \cite[(3.1)]{LS} requires
$q_1\cdots q_{i-1}q_i^3\le D$ at odd indices, and the lower support requires these inequalities at even indices.
Both require $q_1^2\le D$.
The first odd test implies the latter bound, but the even tests leave it separate.
The two supports thus correspond to $B_o$ and $B_-$ at $b=2$ and cutoff $\log D/\log d$.
Our results concern continuous partitions. The parameter $b$ specifies an inequality, and we make no identification of $b$ with sieve dimension.

\subsection{Main results}
Let $\gamma$ be Euler's constant and $c=\e^{-\gamma}$.

\begin{thm}\label{thm:both}
There is a positive real analytic function $\alpha$ on $(1,\infty)$ with $\alpha'(b)>0$ and $\alpha(b)\to\infty$ as $b\to\infty$.
For each fixed $b>1$ there are $K_b^{-}>K_b>0$ and $\epsilon_b>0$ such that
\begin{equation}\label{eq:both}
\begin{aligned}
 H_b(r)&=K_b r^{\alpha(b)}+O_b(r^{\alpha(b)+\epsilon_b}),\\
 G_b(r)&=K_b^- r^{\alpha(b)}+O_b(r^{\alpha(b)+\epsilon_b}).
\end{aligned}
\end{equation}
Equation~\eqref{eq:root} selects the exponent, and \eqref{eq:constants} gives both constants.
For each integer $n\ge2$ there is exactly one $b_n\ge2$ with $\alpha(b_n)=n$. It is algebraic and admits a positive polynomial pair for the two absorbing boundaries. In particular $b_2=2$, and $b_3$ is the root in $(5/2,8/3)$ of $3b^3-9b^2+8=0$.
\end{thm}

\begin{thm}\label{thm:remove}
Let $\kappa=b/(b-1)$ and write $\alpha=\alpha(b)$.
There is a unique $b_*\in(1,2)$ with $\alpha(b_*)=1$.
For fixed $b>1$,
\begin{equation}\label{eq:regimes}
 J_b(r)\sim
 \begin{cases}
 \displaystyle\left(K_b^-+K_b\int_{\kappa}^{\infty}
          \frac{z^{\alpha-1}}{z-1}\dd z\right)r^\alpha,& b<b_*,\\[5pt]
 K_b r\log(1/r),& b=b_*,\\[3pt]
 \displaystyle A_b r,& b>b_*,
 \end{cases}
\end{equation}
where $A_b=\E[(B_o-1)^{-1}]=2/(c\Delta_b(1))$ in the last case, with $\Delta_b$ defined in \eqref{eq:Delta}.
\end{thm}

\begin{thm}\label{thm:tail}
At $b=2$ let
\[
 K=(1-c-c^2/4)^{-1},\qquad
 \ell_{\rm GD}=\E p_1,\qquad
 D_0=\int_0^1\frac{H_2(u)-Ku^2}{u^3}\dd u .
\]
Here $\ell_{\rm GD}$ is the Golomb--Dickman constant and the integral converges absolutely.
With $\epsilon=10^{-11}$,
\begin{equation}\label{eq:linear}
\begin{aligned}
 H_2(r)&=Kr^2+O(r^{2+\epsilon}),\qquad
 G_2(r)=2Kr^2+O(r^{2+\epsilon}),\\
 J_2(r)&=\frac{2\ell_{\rm GD}}{c}r
       +Kr^2\log(1/r)+D_0r^2+O(r^{2+\epsilon}).
\end{aligned}
\end{equation}
The finite term also satisfies \eqref{eq:finite}.
In terms of the right endpoint of the reciprocals, as $v\downarrow0$,
\begin{equation}\label{eq:tail}
\begin{aligned}
 \Prob\{(2B_o)^{-1}>1/2-v\}&=4Kv^2+O(v^{2+\epsilon}),\\
 \Prob\{(2B_-)^{-1}>1/2-v\}&=8Kv^2+O(v^{2+\epsilon}),\\
 \Prob\{(2B_e)^{-1}>1/2-v\}
 &=\frac{4\ell_{\rm GD}}{c}v+4Kv^2\log(1/v)\\
 &\quad+4(D_0-K\log2)v^2+O(v^{2+\epsilon}).
\end{aligned}
\end{equation}
\end{thm}

The scale change is $r=2v$. Continuity at each positive allowance is proved in Section~\ref{sec:exits}.
One can already see a first-order contribution for $B_e$ from $B_e-1\le2(1-p_1)$.
At $b=2$, if $q=r/(1-r)<1$, the event $p_1>1-q/2$ suffices and has probability $-\log(1-q/2)$ by \eqref{eq:select}. It is absent for $B_-$ when $q$ is small.

For integer $\alpha=n\ge1$ the expansion of $J_b$ contains $K_br^n\log(1/r)$ by Corollary~\ref{cor:integer}.
Between consecutive integers the behavior is different.

\begin{thm}\label{thm:cancel}
Suppose $\alpha=\alpha(b)$ is not an integer and put $m=\lfloor\alpha\rfloor$, $\kappa=b/(b-1)$.
For every $0<\epsilon<\min(\epsilon_b,m+1-\alpha)$,
\begin{equation}\label{eq:fractional}
 \begin{aligned}
 J_b(r)&=\sum_{j=1}^m M_b(j)r^j+C(b)r^\alpha+O_{b,\epsilon}(r^{\alpha+\epsilon}),\\
 C(b)&=K_b^-+K_b\sum_{k=1}^\infty\frac{\kappa^{\alpha-k}}{k-\alpha},
 \qquad M_b(j)=\int_0^1 H_b(u)u^{-j-1}\dd u\quad(1\le j\le m) .
 \end{aligned}
\end{equation}
When $m=0$ the sum over $j$ is empty and $C(b)>0$.
Set $b_1=b_*$. In each interval $b_m<b<b_{m+1}$ with $m\ge1$, the coefficient $C(b)$ has exactly one zero. At that zero $C'(b)>0$.
\end{thm}

The theorem concerns the coefficient of $r^\alpha$. At a cancellation it gives a power saving after the integer powers through $r^m$ and leaves the next nonzero term undetermined.

\subsection{Context and method}
Handa \cite[Theorems 2.1 and 5.4]{Handa} gives the correlation functions and the joint law of finitely many leading parts.
For fixed $r$, a strong test can fail only at $i<b(1-r)/r$, since $p_i\le1/i$. A fixed truncation cannot work for all small $r$.
For instance, at $b=2$ take $q=r/(1-r)=1/n$ and the first $n$ parts close to $1/n$ with sufficiently small remaining mass.
For odd $n\ge3$ the first odd failure is at $n$, since each earlier odd index has at least two large parts to its right.
This configuration has positive probability by the Poisson construction below, putting $n$ points close to $1/(2n)$, excluding other points above a small cutoff and requiring small mass below it.

Iwaniec \cite[(5.2), (5.4)--(5.8)]{Iwaniec} studied $(yQ)'=a_0 Q+a_1 Q(y+1)$, including integral representations, Taylor subtractions and polynomial cases. Our parameters are $(a_0,a_1)=(\lambda,\pm1)$.
In the special case $\lambda=2$ his pair in (6.10)--(6.11) at sieve dimension one is exactly $V_2,W_2$ below. The relation following his (6.18) gives $V_2(2)=-V_2(1)$.
Even the determinant formed from values at consecutive arguments has a precedent in the two equations following (7.12)--(7.13) on p.~196, there with coefficients $(\varkappa,\pm\varkappa)$ in Iwaniec's notation for the sieve dimension and a different boundary normalization.
Here the jump rate stays fixed and we vary $\lambda$ to find a probability law for returns.
Bradley \cite[Definition 1 and Proposition 1]{Bradley} treats the two advanced equations used here, including the power normalization and polynomial cases.
Sarajian and Weingartner \cite[Theorems 3 and 5 and Lemma 17]{SW} study the all-position constraint, its scalar transform and the intersection of the two sieve supports.
Section~\ref{sec:zero} identifies their real zero in our notation.
The first descent in our construction concerns that all-position problem.
For the alternating problem, a path at the same height can return or exit according to its phase.
The return transform couples the two scalar solutions at two different heights.
This gives an exponent strictly below the all-position exponent $\Lambda_b$, two distinct leading constants and, on removing the largest-point bound, the three regimes in \eqref{eq:regimes}.

Sections~\ref{sec:exits}--\ref{sec:renew} develop the exit representation and renewal estimate.
Section~\ref{sec:poly} treats the critical parameter and polynomial pairs.
Sections~\ref{sec:deletion} and~\ref{sec:two} evaluate the effect of deleting the first inequality and the constants at $b=2$.
Section~\ref{sec:single} gives the single-threshold result. Appendix~\ref{sec:explicit} quantifies the error exponent.
Appendices~\ref{sec:three} and~\ref{sec:failure} give a second evaluation by cycle occupation and a comparison using first failure.

\section{From total mass to exit time}\label{sec:exits}
\subsection{Conditioning by scale}
On $(0,1]$ take a Poisson process of intensity $\dd x/x$, with points $x_1>x_2>\cdots$ and total $S=\sum_i x_i$.
Under $S\le1$, $(x_i/S)$ has law $\PD(1)$, independently of the uniform scale $S$.
See Arratia, Barbour and Tavar\'e \cite{ABT}, James, Orbanz and Teh \cite[Proposition 4.5]{JOT} and Bernal, Flores and Jaramillo \cite[Lemma 3.3]{BFJ}.
We record the normalization because the exit calculation uses the unrestricted density of the total.

Under the unconditioned law $\E S=1$, $\E S^2=3/2$, and $S$ has all positive exponential moments.
The Poisson Laplace functional gives
\[
 E(t)=\int_0^t(1-\e^{-u})\,\frac{\dd u}{u},\qquad
 \psi(t)=\E\e^{-tS}=\exp(-E(t)).
\]
For $0<a\le1$, the event $S\le a$ forces the interval $(a,1]$ to be empty.
This has probability $a$, and rescaling the remaining points by $1/a$ restores the original law.
Keeping an arbitrary event of the normalized partition in this argument shows that $S$ has constant density $\Prob(S\le1)$ on $(0,1)$, and is independent of the partition under $S\le1$.
Hence $\lim_{t\to\infty}t\psi(t)=\Prob(S\le1)$.
On the other hand,
\[
 \sum_{k=1}^n\frac1k
 =\int_0^n(1-(1-u/n)^n)\,\frac{\dd u}u .
\]
In the difference with $E(n)$ the integrand is bounded by 1 on $(0,1)$ and by $\e^{-u}/u$ on $(1,n)$.
Dominated convergence followed by squeezing between consecutive integers gives $E(t)-\log t\to\gamma$. The density is therefore $c$.
On scaling to $(0,T]$, for total mass $0<s<T$ the joint law is $(c/T)\dd s$ times the normalized partition law.

Here is a direct check of the identification of that law.
Apply the multivariate Mecke formula \cite[(1.9)--(1.10)]{Last} to ordered distinct points $u_1,\ldots,u_k$ in $(0,1]$. Let $r$ be the remaining total.
On $s=r+\sum u_j\le1$ the resulting measure is $c\dd r\prod_j\dd u_j/u_j$.
The change $u_j=sv_j$, $r=s(1-\sum v_j)$ has absolute Jacobian $s^k$.
Integrating over $0<s<1$ and dividing by $c$ yields the conditional correlation measure
\[
 \ind_{\{\sum v_j<1\}}\prod_{j=1}^k\frac{\dd v_j}{v_j}\qquad(v_j>0).
\]
This is \cite[(2.3)]{Handa} at parameters $(0,1)$.
There are at most $\lfloor1/a\rfloor$ masses in $[a,1]$ for $0<a<1$.
Counts in finitely many disjoint subintervals therefore have a polynomial probability generating function. All its derivatives at the all-ones vector are determined by the correlation measures. Letting $a\downarrow0$ determines the process.

Decomposition at the largest point gives $S\overset{\rm d}=V(1+S')$, where $V$ is uniform on $(0,1)$ and independent of the copy $S'$ of $S$. In particular $S$ has a density.
Given $x_i$ and all larger points, $r_i=\sum_{j>i}x_j$ has law $x_i S'$ by independence of successive exponential gaps in logarithmic coordinates.
For fixed $q>0$ and any fixed $d>0$, equality in the test $dp_i-\sum_{j>i}p_j\le q$ means
$d x_i-r_i=q(\sum_{j\le i}x_j+r_i)$.
This determines $r_i$ uniquely, a null event even after conditioning on $S\le1$.
All candidate differences tend to zero. A positive supremum is attained, so a countable union suffices.
This proves the asserted continuity and justifies changing strict inequalities at positive allowances.

One more consequence of the same calculation is a deletion formula.
If $P^{(i)}$ is the decreasing remainder after deleting $p_i$ and dividing by $1-p_i$, then for nonnegative measurable $\Phi$,
\begin{equation}\label{eq:select}
 \E\sum_i \Phi(p_i,P^{(i)})=\int_0^1 \E\Phi(x,P)\frac{\dd x}{x},
 \qquad P=(p_i)_{i\ge1}\sim\PD(1).
\end{equation}
Indeed in the one-point Mecke formula \cite[(1.7)]{Last} retain the normalized remainder when writing its mass as $m$ and the selected point as $z$.
On $s=m+z\le1$ the measure is $c\dd m\dd z/z$ times the independent partition law.
The change $(z,m)=(sx,s(1-x))$ gives $c\dd s\dd x/x$.
Integrate in $s$ and divide by $c$. This is also the usual deletion identity after undoing size bias \cite[Corollary 5]{GHP}.

\subsection{Scanning upwards}
For $q=r/(1-r)$ let $s=1/q$ and $w=\log(1+s)=-\log r$.
Scale the parts to $u_i=sp_i$, and put $a_i=\sum_{j>i}u_j$.
The strong and weak tests at position $i$ are
\[
 bu_i\le1+a_i,\qquad (b-1)u_i\le1+a_i ,
\]
respectively. A strong pass implies a weak pass at the next smaller point by
$bu_{i+1}\le bu_i\le1+u_{i+1}+a_{i+1}$.
Thus $H_b$ tests alternately starting strong at the largest point. Starting weak gives exactly $G_b$, since the first weak test is $bp_1\le1+q$.

Extend the process to $(0,\infty)$ and call it $\mathcal X$. Scan upwards starting at $x=1/b$, with time $t=\log(bx)$ and height
\[
 Y_t=\frac{1+\sum_{p\in\mathcal X,\ p\le x}p}{x}.
\]
The initial height is $b+S'$ with an unconditioned copy of $S$ independent of the points above $1/b$. All smaller points automatically pass.
Between points $\dot Y=-Y$. Points arrive at rate one, raise the height by one and flip the phase.
Ignoring killing and the phase, $Y_t-b\e^{-t}$ is the stationary Dickman Ornstein--Uhlenbeck process with unit parameters \cite[Theorem 3.1]{GKLP}. Its random part is a sum of exponentially decaying jumps over the whole past in logarithmic time.
Phase $\EE$ means the next test is weak and phase $\OO$ means it is strong.
The thresholds are $b_{\EE}=b-1$ and $b_{\OO}=b$.
Exit on descending continuously to the current threshold.
A jump exactly at the threshold has probability zero. Every surviving jump lands above the new threshold.

Run the two initial phases separately and add their probability measures.
Let $R_i$ denote the resulting finite-exit time measure in phase $i$.
At a finite upper cutoff $T>1/b$ only finitely many points lie in $(1/b,T]$.
The terminal phase is the phase just after the last such point, or the initial phase if there is none.
For this parity count alone we continue flipping phases at all scanned points even after an exit. Survival up to $T$ is not required.
This phase and the parity of the finite number of scanned points specify the initial phase uniquely.
We assign no parity to the infinitely many smaller points.

\begin{lem}\label{lem:exit}
Write $\kappa=b/(b-1)$ and $a=\log\kappa$. On $w>0$ the two time measures satisfy
\begin{equation}\label{eq:exit}
 R_{\EE}(\dd(w+a))=c(b-1)H_b(\e^{-w})\dd w,\qquad
 R_{\OO}(\dd w)=cbG_b(\e^{-w})\dd w .
\end{equation}
There is no earlier mass in either phase.
\end{lem}
\begin{proof}
Take a bounded nonempty Borel set $C\subset(0,\infty)$ of total masses, and $T$ larger than both $\sup C$ and $(1+\sup C)/(b-1)$.
An exit in phase $i$ with no further point before $T$ occurs at $x=(1+s)/b_i$ for total mass $s$.
Conversely, a passing point $p>1/b$ in pre-jump phase $j$ satisfies $b_jp\le 1+\sum_{q'<p}q'$, or $Y_{t-}\ge b_j$.
As height decreases between jumps, successful paths have not exited before any scanned point.
The largest point satisfies $(b+1)u_1\le1+s$ for a strong start and $bu_1\le1+s$ for a weak one, placing the prescribed exit after it.
The two terminal phases are respectively $\EE$ and $\OO$.
If no point exceeds $1/b$, either test sequence passes and the path descends directly from the specified initial phase.

Let $\sigma$ be the exit time and $X_\sigma=\e^\sigma/b$ its position.
By the strong Markov property the probability of no further point up to $T$ is $X_\sigma/T$ on the specified exits.
On setting $F_{\EE}=H_b$, $F_{\OO}=G_b$ and writing $i_t$ for the phase, each successful configuration is counted once, so
\[
 \sum_{j\in\{\EE,\OO\}}\E_j\!\left[
 \ind_{\{\sigma<\infty,\,i_\sigma=i,\,b_iX_\sigma-1\in C\}}\frac{X_\sigma}{T}\right]
 =\frac{c}{T}\int_C F_i((1+s)^{-1})\dd s .
\]
Each expectation starts at $b+S'$, and the left integrand is zero off the indicated event.
Now $t=w+\log(b/b_i)$ and $\dd s=b_i x\dd w$, giving \eqref{eq:exit}.
The earliest possible times are $a$ and 0 respectively. Equality requires zero initial Poisson mass, a null event.
\end{proof}

\section{Two scalar equations and a first zero}\label{sec:zero}
\subsection{Normalization and analytic continuation}
For the free height process the drift is $-y$ and jumps of size one arrive at rate one.
The phase generator is
\[
 (\LL \phi)_i(y)=-y\phi_i'(y)+\phi_j(y+1)-\phi_i(y),\qquad j\ne i .
\]
To solve $(\LL+\lambda)\phi=0$ we use the sum and difference of the components.
The two scalar functions for $y>0$ are
\begin{equation}\label{eq:VW}
\begin{aligned}
 V_\lambda(y)&=\frac{1}{\Gamma(-\lambda)}
 \int_0^\infty \e^{-yt+E(t)} t^{-\lambda-1}\dd t
 &&(\Re\lambda<0),\\
 W_\lambda(y)&=\E[(y+S)^{\lambda-2}]
 &&(\lambda\in\mathbb C).
\end{aligned}
\end{equation}
These are the functions $q^*$ of Bradley \cite[(1.1), Definition 1 and Proposition 1]{Bradley} with one forward shift of size 1, unshifted coefficient $\lambda-1$ and shifted coefficient $+1$ or $-1$.
The sums of the coefficients are $\lambda$ and $\lambda-2$, respectively.
For $W$ the integral with kernel $\e^{-yt-E(t)}t^{1-\lambda}/\Gamma(2-\lambda)$ holds when $\Re\lambda<2$.
See also Wheeler \cite{Wheeler} for the history of related equations.
For scalar first passage Novikov \cite[Theorems 2 and 3, Russian edition]{Novikov} gives a Laplace transform and the existence of a positive exponential moment.
Use the negative of the height, mean reversion rate one and driving process $-N_t$ with unit Poisson rate. For a start $-y$ and target $-d$ with $y>d>0$, condition (22) reduces to $0>-d$ and the negative part of the driving process at time 1 has all moments.
In this specialization (8) on p.~342 of the Russian original of \cite{Novikov} gives $\varphi(u)=-E(u)$. For $s>0$ the definition before Lemma 1 on p.~343 then gives $H(s,-y)=\Gamma(s)V_{-s}(y)$. The change of normalization in Theorem 2 cancels in the quotient.
For a different partition problem, \cite[Theorem 6.1]{IT} uses the same free descent from 1 to a level in $(0,1]$ and resets the height at a later arrival.
Related crossing transforms occur in Borovkov and Novikov \cite[(4), (10)]{BN}.
Their Theorem 1 assumes a positive transform parameter and $\varphi(K)=+\infty$. For the negative of our free height the formal cumulant there is $-E(t)$ at an infinite upper endpoint. We derive the positive exponential moments used here directly.

Write $\e^{E(t)}=\sum_{k\ge0}a_k t^k$ near zero.
For $N\ge0$ and $\Re\lambda<N+1$ we use the following real-axis continuation, with $(z)_k$ the rising factorial,
\begin{equation}\label{eq:continue}
 \begin{aligned}
 V_\lambda(y)&=\sum_{k=0}^N a_k(-\lambda)_k y^{\lambda-k}\\
 &\quad+\frac{1}{\Gamma(-\lambda)}
 \int_0^\infty \e^{-yt}\left(\e^{E(t)}-\sum_{k=0}^N a_k t^k\right)t^{-\lambda-1}\dd t .
 \end{aligned}
\end{equation}
The whole subtraction is damped by $\e^{-yt}$. Its remainder is $O_N(t^{N+1})$ at zero, and $\e^{E(t)}=O(1+t)$ at infinity.
Thus on $\Re y>0$ the integral is locally uniformly convergent, including after any fixed number of parameter derivatives on compact subsets of the stated domain.
The identity follows first in $\Re\lambda<0$ by the gamma integral. The formulas for different $N$ agree on overlaps and $1/\Gamma$ is entire.
This gives joint holomorphy for all $\lambda$ and $\Re y>0$, using the principal logarithm.
For $W$ the same assertion follows from the moments of $S$ and the lower bound on $\Re y$ on compact sets.

For real $y\to\infty$, uniformly in each compact complex parameter set,
\begin{equation}\label{eq:growth}
 V_\lambda(y)=y^\lambda(1+O(1/y)),\qquad
 W_\lambda(y)=y^{\lambda-2}(1+O(1/y)).
\end{equation}
In \eqref{eq:continue} choose $N$ with $\sup\Re\lambda<N+1$. The remainder from $0<t<1$ is $O(y^{\Re\lambda-N-1})$ by $v=yt$, while the tail decays exponentially.
For $W$, bound $(1+S/y)^{\lambda-2}-1$ by $C(S/y)(1+S)^m$ with fixed $m$ on the compact set and average.
Differentiation in $y$ and integration by parts in $t$ using $tE'(t)=1-\e^{-t}$ in the initial integral domains give
\begin{equation}\label{eq:scalar}
 \begin{aligned}
 yV_\lambda'(y)&=(\lambda-1)V_\lambda(y)+V_\lambda(y+1),\\
 yW_\lambda'(y)&=(\lambda-1)W_\lambda(y)-W_\lambda(y+1).
 \end{aligned}
\end{equation}
They hold for all $\lambda$ by continuation. Primes here denote height derivatives.
Averaging $V_\lambda(y+S)$ first in $\Re\lambda<0$ cancels $\e^{E(t)}$ against $\psi(t)$.
By the compact bounds in \eqref{eq:growth} the expectation continues as well, so
\begin{equation}\label{eq:average}
 \E V_\lambda(y+S)=y^\lambda\qquad(y>0).
\end{equation}

\subsection{Free descent}
For any $d>0$ let $T_d$ be the first continuous descent of the free process to $d$ starting from $y\ge d$, with $T_d=0$ at $y=d$.
Write $N_t$ for the Poisson jump count.
Set
\[
 \Lambda_d=\inf\{\lambda>0: V_\lambda(y)=0\ \text{for some }y\ge d\},
\]
initially allowing an infinite infimum.

\begin{lem}\label{lem:zero}
For every $d>0$, $0<\Lambda_d<\infty$, $V_{\Lambda_d}(d)=0$ and $V_{\Lambda_d}(y)>0$ for $y>d$.
For $0\le\lambda<\Lambda_d$,
\begin{equation}\label{eq:stop}
 \E_y\e^{\lambda T_d}=\frac{V_\lambda(y)}{V_\lambda(d)},\qquad
 \E_y[(-1)^{N_{T_d}}\e^{\lambda T_d}]
       =\frac{W_\lambda(y)}{W_\lambda(d)}.
\end{equation}
For $y>d$ the first moment in \eqref{eq:stop} diverges as $\lambda\uparrow\Lambda_d$.
The function $d\mapsto\Lambda_d$ is strictly increasing.
\end{lem}
\begin{proof}
Since $V_0=1$, continuity and \eqref{eq:growth} give $\Lambda_d>0$.
For $0\le\lambda<\lambda'<\Lambda_d$, continuity from $V_0=1$ shows that $V_{\lambda'}$ is positive on $[d,\infty)$ with positive infimum.
Stop $\e^{\lambda't}V_{\lambda'}(Y_t)$ at $T_d\wedge t$.
By \eqref{eq:scalar} this preserves its expectation. Localization at bounded times is legitimate because $\sup_{u\le t}Y_u\le y+N_t$ and the functions have polynomial growth on $[d,\infty)$.
The positive infimum and monotone convergence for $\e^{\lambda'(T_d\wedge t)}$ now give almost sure descent and $\E_y\e^{\lambda'T_d}<\infty$.
For the smaller exponent use the two martingales from \eqref{eq:scalar}, inserting $(-1)^{N_t}$ for $W_\lambda$.
On $[d,\infty)$ both absolute values $|V_\lambda|,|W_\lambda|$ are bounded by $C V_{\lambda'}$.
The part still running at $t$ contributes at most $C\e^{-(\lambda'-\lambda)t}V_{\lambda'}(y)$ in absolute value. This proves \eqref{eq:stop}.

Take $y=d+1$ and choose $h>0$ so small that
$\e^{-h}(d+1)>d$ and $\e^{-h}(d+2)>d+1$.
At least one jump per interval of length $h$ keeps the height above $d$ and restores at least $d+1$ at each endpoint.
Thus $\Prob_{d+1}(T_d>nh)\ge(1-\e^{-h})^n$.
Finiteness of all positive exponential moments would contradict this bound, so $\Lambda_d<\infty$.

By \eqref{eq:growth} zeros with parameters close to $\Lambda_d$ cannot escape to infinity.
Compactness gives a zero at $\Lambda_d$ and $V_{\Lambda_d}\ge0$ on $[d,\infty)$.
An interior zero would have derivative zero and hence, by \eqref{eq:scalar}, would propagate to all its positive integer translates. This contradicts \eqref{eq:growth}.
The zero is therefore at $d$ only, proving the divergence in \eqref{eq:stop}.
For $d'>d$ the function $V_\lambda$ is strictly positive on $[d',\infty)$ for $0\le\lambda\le\Lambda_d$.
The uniform asymptotic and compactness extend this positivity to a slightly larger parameter interval. Thus $\Lambda_{d'}>\Lambda_d$.
\end{proof}

There is an exact identification with the scalar transform of Sarajian and Weingartner \cite[(8), Lemma 17]{SW}. For $a>0$ their entire function $g_a$ has the representation
\[
 g_a(s)=\frac{1}{a^{s+1}\Gamma(s)}
       \int_0^\infty t^s\exp(-t/a+E_1(t))\dd t
       \qquad(\Re s>0).
\]
Writing $E_1(t)=\int_t^\infty \e^{-u}\dd u/u$, we have $E(t)=\gamma+\log t+E_1(t)$ by differentiation and the limit in Section~\ref{sec:exits}.
Substitution in their integral gives
\begin{equation}\label{eq:SW}
 g_{1/d}(s)=c\, d^{s+1}V_{-s}(d)
\end{equation}
first for $\Re s>0$ and then by continuation.
In particular $\Lambda_d$ equals their $\lambda_{1/d}$, the negative of the rightmost real zero.
For a direct check of the half-plane, the first identity in \eqref{eq:stop} after multiplication by $V_\lambda(d)$ continues to $\Re\lambda<\Lambda_d$ by exponential integrability.
A zero of $V_\lambda(d)$ there would imply $V_\lambda(y)=0$ for every $y\ge d$, contrary to \eqref{eq:growth}.
Section~\ref{sec:single} treats the full boundary line.

\section{The alternating return equation}\label{sec:return}
At the first descent to $b$ an $\OO$ path exits, while an $\EE$ path starts a round at $(\EE,b)$.
A jump-free interval of length $a=\log(b/(b-1))$ gives an exit in $\EE$.
Otherwise the first jump ends between $b$ and $b+1$ in $\OO$.
The process runs freely until it descends to $b$, giving a return in $\EE$ or an exit in $\OO$.
This description includes a jump-free initial descent to $b$.
All rounds terminate almost surely by Lemma~\ref{lem:zero}, and exit eventually occurs because each round has exit probability at least $\e^{-a}$.

Write $\tau_b$ for the duration of one round.
Let $P_b(\lambda), Q_{\EE}(\lambda), Q_{\OO}(\lambda)$ be the expectations of $\e^{\lambda\tau_b}$ restricted respectively to return, exit in $\EE$ and exit in $\OO$.
Thus $Q_{\EE}(\lambda)=\e^{(\lambda-1)a}$.
These expectations and the initial descent moment are finite for real $\lambda<\Lambda_b$. Indeed the first wait in a round is bounded, and \eqref{eq:stop} is bounded for post-jump heights in $[b,b+1]$. At the random initial height use \eqref{eq:average}.
The transforms are holomorphic on $\Re\lambda<\Lambda_b$.

For $0\le\lambda<\Lambda_b$, stop $(V_\lambda,V_\lambda)$ and $(W_\lambda,-W_\lambda)$ with weight $\e^{\lambda t}$ at the round end.
One may stop first at the earlier of the first jump and time $a$, and then use \eqref{eq:stop} on the free segment.
Suppressing the argument $\lambda$ of the transforms gives
\[
 \begin{aligned}
 1-P_b&=Q_{\EE}\frac{V_\lambda(b-1)}{V_\lambda(b)}+Q_{\OO},\\
 1-P_b&=Q_{\EE}\frac{W_\lambda(b-1)}{W_\lambda(b)}-Q_{\OO}.
 \end{aligned}
\]
Consequently
\begin{equation}\label{eq:D}
 \begin{aligned}
 D(b,\lambda)&=\frac{V_\lambda(b-1)}{V_\lambda(b)}
             +\frac{W_\lambda(b-1)}{W_\lambda(b)},\\
 1-P_b(\lambda)&=\tfrac12 \e^{(\lambda-1)a}D(b,\lambda).
 \end{aligned}
\end{equation}

\begin{prop}\label{prop:root}
The equation
\begin{equation}\label{eq:root}
 D(b,\alpha(b))=0,\qquad 0<\alpha(b)<\Lambda_b
\end{equation}
has exactly one solution. It satisfies $\Lambda_{b-1}<\alpha(b)<\Lambda_b$, is real analytic in $b$ and has positive derivative.
\end{prop}
\begin{proof}
Two early jumps followed by a jump-free descent give a return with positive probability.
Thus $P_b$ is strictly increasing and $P_b(0)<1$.
At the first zero, \eqref{eq:scalar} gives
\[
 -(b-1)^{1-\Lambda_b}V_{\Lambda_b}(b-1)
   =\int_{b-1}^b y^{-\Lambda_b}V_{\Lambda_b}(y+1)\dd y>0.
\]
Hence $D(b,\lambda)\to-\infty$ as $\lambda\uparrow\Lambda_b$, proving existence and uniqueness by \eqref{eq:D}.
At the root $V_\alpha(b-1)<0$, because $W_\alpha$ is positive.
It follows that $\alpha>\Lambda_{b-1}$.

Put $\alpha=\alpha(b)$ and $\mu(b)=P_b'(\alpha)>0$.
Use the normalized functions
\[
 A(y)=V_\alpha(y)/V_\alpha(b),\qquad B(y)=W_\alpha(y)/W_\alpha(b).
\]
At the root,
\begin{equation}\label{eq:derivatives}
 \partial_\lambda D=-2\e^{-(\alpha-1)a}\mu(b),\qquad
 \partial_b D=\frac{B(b-1)}{b}\{A(b+1)+B(b+1)\}>0 .
\end{equation}
The first identity follows from \eqref{eq:D}. For the second, $A(b)=B(b)=1$ and $A(b-1)=-B(b-1)$. Hence $(A+B)'(b-1)=0$ by \eqref{eq:scalar}.
At fixed $\lambda$ only the two denominator derivatives remain, giving $B(b-1)(A'(b)-B'(b))$, as claimed.

Choose $\alpha<\lambda_0<\Lambda_b$.
Positivity of $V_\lambda$ for $0\le\lambda\le\lambda_0$ on $[b,\infty)$ persists on $[b-\delta,\infty)$ for some $\delta>0$, by compactness on the added interval.
The implicit root thus stays in the admissible range for nearby thresholds.
Joint analyticity and \eqref{eq:derivatives} give $\alpha'(b)=-\partial_b D/\partial_\lambda D>0$.
Finally, \eqref{eq:growth} implies $\Lambda_d\to\infty$ as $d\to\infty$, by positivity for all $\lambda$ in any fixed compact positive interval including zero. The lower bound proves $\alpha(b)\to\infty$.
\end{proof}

\section{The two leading constants}\label{sec:renew}
\subsection{A renewal estimate}
We include the standard smoothing argument to specify how the exponent depends on the strip. For quantitative renewal estimates under a uniform component condition see Bardet, Christen and Fontbona \cite[Corollary 1]{BCF}.
For a measure $\nu$ write $\widehat\nu(z)=\int\e^{-zt}\nu(\dd t)$ and use $*$ for convolution.

\begin{lem}\label{lem:renew}
Let $P$ be a probability on $(0,\infty)$ with a nonzero absolutely continuous component and mean $\mu$.
Let $\eta,Q,\nu_0$ be finite positive measures on $[0,\infty)$, allowing zero measures.
Suppose all four measures have a positive exponential moment.
If
\[
 \nu=\nu_0+\eta*\left(\sum_{j\ge0}P^{*j}\right)*Q
\]
has a continuous density $u(t)$ for all sufficiently large $t$, with $\e^{-\rho t}u(t)$ nonincreasing there for some fixed $\rho>0$, then for some $\epsilon>0$,
\[
 u(t)=\mass{\eta}\mass Q/\mu+O(\e^{-\epsilon t}).
\]
Here $P^{*0}=\delta_0$.
\end{lem}
\begin{proof}
For $\Re z>0$,
$\widehat\nu=\widehat{\nu_0}+\widehat\eta\,\widehat Q/(1-\widehat P)$.
An absolutely continuous component of mass $\rho_0>0$ gives $|\widehat P(i\xi)|<1$ for $\xi\ne0$ and, by the Riemann--Lebesgue lemma, $\limsup_{|\xi|\to\infty}|\widehat P(i\xi)|\le1-\rho_0$.
Also
\[
 |\widehat P(a+i\xi)-\widehat P(i\xi)|
 \le |a|\int t\e^{|a|t}P(\dd t).
\]
By the moment condition, compactness and $1-\widehat P(z)=\mu z+O(z^2)$ we may choose $b>0$ such that on $|\Re z|\le b$ the only possible pole is simple at zero, with residue $m=\mass\eta\mass Q/\mu$.
The transform is uniformly bounded in this strip away from zero.

Take a nonnegative smooth kernel of integral 1 compactly supported in $(0,1)$, and use $k_h(t)=h^{-1}k(t/h)$ and its reflection for $0<h\le1$.
Two integrations by parts bound both transforms by $O(\min(1,h^{-2}|\Im z|^{-2}))$ throughout the strip.
Since $\e^{-bt}\nu(\dd t)$ is finite, Fourier inversion applies to either convolution on $\Re z=b$.
For fixed $h$ shift the line to $-b$. The horizontal integrals vanish, both kernel transforms are 1 at zero, and the integral of the absolute value of each kernel transform on the new line is $O(1/h)$ uniformly in $h$.
The left and right averages are therefore both $m+O(\e^{-bt}/h)$.
For sufficiently large $t$, monotonicity bounds the left average below by $\e^{-\rho h}u(t)$ and the right average above by $\e^{\rho h}u(t)$.
This yields $u(t)=m+O(h+\e^{-bt}/h)$.
Choose $h=\e^{-bt/2}$.
\end{proof}

\subsection{Applying the estimate to the exits}
Write $\alpha=\alpha(b)$, $\mu(b)=P_b'(\alpha)$.
Weight all time measures by $\e^{\alpha t}$.
Let $\eta_{\EE},\eta_{\OO}$ be the two measures at the first descent to $b$, split according to arrival phase and summed over the two initial laws.
Let $P,Q^*_{\EE},Q^*_{\OO}$ denote the weighted time measures for return and the two exits in one round.
For example $P(C)=\E_{\EE,b}[\e^{\alpha\tau_b}\ind_{\{\tau_b\in C,\ \mathrm{return}\}}]$.
Their masses are $1,Q_{\EE}(\alpha),Q_{\OO}(\alpha)$.
On each initial free descent precisely one choice of initial phase arrives in $\EE$, the other in $\OO$.
By \eqref{eq:stop} and \eqref{eq:average},
\begin{equation}\label{eq:masses}
 \mass{\eta_{\EE}}=\mass{\eta_{\OO}}=I_b
  :=\frac{b^\alpha}{V_\alpha(b)},\qquad
 Q_{\OO}(\alpha)=\e^{(\alpha-1)a}\frac{W_\alpha(b-1)}{W_\alpha(b)}.
\end{equation}
The last identity is the signed stopping equation with $P_b(\alpha)=1$.
All measures just defined have positive exponential moments because $\alpha<\Lambda_b$.

Every return requires at least two jumps. Their times $t_j$ in a returning round satisfy $b\e^{\tau_b}=b+\sum_j\e^{t_j}$, so $\tau_b\ge\log(1+2/b)$.
Restrict to two sufficiently early jumps $0<t_1<t_2$ and no further jump before the returning descent.
The pair has positive density on an open triangle, and $\log((b+\e^{t_1}+\e^{t_2})/b)$ has positive derivative in $t_2$.
Thus $P$ has a nonzero absolutely continuous component and mean $\mu(b)$.

Put $\widetilde R_i(\dd t)=\e^{\alpha t}R_i(\dd t)$, $\UU=\sum_{j\ge0}P^{*j}$.
The strong Markov property gives the locally finite decompositions
\[
 \widetilde R_{\EE}=\eta_{\EE}*\UU*Q^*_{\EE},\qquad
 \widetilde R_{\OO}=\eta_{\OO}+\eta_{\EE}*\UU*Q^*_{\OO}.
\]
By \eqref{eq:exit}, after removal of the tilt the densities are continuous and nonincreasing for $t>a$.
We need no monotonicity across $a$.
Lemma~\ref{lem:renew} gives the two density limits $I_bQ_i(\alpha)/\mu(b)$ with exponentially small errors.
Evaluate at $t=w+a$ for $\EE$ and $t=w$ for $\OO$.
Since $\e^{-\alpha a}Q_{\EE}(\alpha)/(b-1)=1/b$, this proves \eqref{eq:both} with
\begin{equation}\label{eq:constants}
 K_b=\frac{I_b}{cb\mu(b)},\qquad
 \frac{K_b^-}{K_b}=\e^{(\alpha-1)a}\frac{W_\alpha(b-1)}{W_\alpha(b)} .
\end{equation}
In particular $K_b^{-}>K_b$ for every $b>1$. Indeed the ratio in \eqref{eq:constants} is the quotient of $y^{1-\alpha}W_\alpha(y)$ at $b-1$ and $b$, and its underlying function has derivative $-y^{-\alpha}W_\alpha(y+1)<0$ by \eqref{eq:scalar}.
No uniformity in $b$ is claimed.

\subsection{A Mellin identity}
For real $0\le\lambda<\alpha$ the full exit moments are finite by the same decomposition, now with return mass $P_b(\lambda)<1$.
Define
\begin{equation}\label{eq:Delta}
 \Delta_b(\lambda)=V_\lambda(b-1)+V_\lambda(b)\frac{W_\lambda(b-1)}{W_\lambda(b)}
                 =V_\lambda(b)D(b,\lambda).
\end{equation}
Summing the geometric series gives the $\EE$ exit moment
$b^\lambda Q_{\EE}(\lambda)/(V_\lambda(b)(1-P_b(\lambda)))$.
By \eqref{eq:exit} and \eqref{eq:D},
\begin{equation}\label{eq:Mellin}
 M_b(\lambda):=\int_0^1 H_b(r)r^{-1-\lambda}\dd r
 =\frac{2(b-1)^{\lambda-1}}{c\Delta_b(\lambda)} .
\end{equation}
In particular \eqref{eq:both} extends this Mellin transform, after subtraction of $K_b/(\alpha-\lambda)$, to $\Re\lambda<\alpha+\epsilon_b$.
The right side is meromorphic there, interpreting it as a quotient after clearing $W_\lambda(b)$.
Near the real root the denominator in \eqref{eq:Delta} is analytic and has a simple zero by \eqref{eq:derivatives}.
Matching the coefficient and the constant term gives
\begin{equation}\label{eq:finite}
 \begin{aligned}
 K_b&=-\frac{2(b-1)^{\alpha-1}}{c\Delta_b'(\alpha)},\\
 D_{0,b}&:=\int_0^1\{H_b(u)-K_bu^\alpha\}\frac{\dd u}{u^{\alpha+1}}
 =K_b\left(\frac{\Delta_b''(\alpha)}{2\Delta_b'(\alpha)}-\log(b-1)\right).
 \end{aligned}
\end{equation}
Primes on $\Delta_b$ denote parameter derivatives. The integral is absolutely convergent by \eqref{eq:both}, and $D_0=D_{0,2}$.

\section{Critical parameters and polynomial pairs}\label{sec:poly}
At an integer $n\ge0$ the polynomial $V_n(y)=\sum_{k=0}^n a_k(-n)_k y^{n-k}$ is monic by \eqref{eq:continue}.
For $n\ge2$ the polynomial $W_n(y)=\E(y+S)^{n-2}$ is monic too.
Both have rational coefficients by the power series of $\exp(\pm E(t))$.
The polynomial nature of the scalar solutions is classical \cite[pp.~180--185]{Iwaniec}, \cite[Definition 1]{Bradley}.
The two boundary values select particular pairs.

\subsection{Checking that a candidate root is admissible}
If $V_n>0$ on $[b,\infty)$, then $n<\Lambda_b$.
Indeed \eqref{eq:growth} and compactness extend this positivity to $n+\delta$ for some $\delta>0$.
The positive lower bound for $V_{n+\delta}$ and bounded-time stopping give $\E_{b+1}\e^{(n+\delta)T_b}<\infty$.
If $\Lambda_b\le n$, this contradicts the divergence in Lemma~\ref{lem:zero}.

For $n=1$ we have $V_1(y)=y-1$ and $W_1(y)=j(y):=\E[(y+S)^{-1}]$ for $y>0$.
In particular $1<\Lambda_b$ for $b>1$.
The condition $\alpha(b_*)=1$ is
\begin{equation}\label{eq:critical}
 (b_*-1)j(b_*-1)=(2-b_*)j(b_*).
\end{equation}
On $(1,2)$ the left side increases strictly from zero by dominated convergence and monotonicity of $z/(z+S)$.
The right side decreases strictly to zero, proving uniqueness. The root is approximately $1.31010424$.

For $n=2$, $V_2(y)=y^2-2y+1/2$ and $W_2=1$.
We have $V_2(1)=-1/2$, $V_2(2)=1/2$, and $V_2>0$ on $[2,\infty)$.
Thus $\alpha(2)=2$. The polynomial pair in this case, with a convenient common normalization, is
\begin{equation}\label{eq:h}
 h_{\EE}(y)=(y-1)^2,\qquad h_{\OO}(y)=y(y-2).
\end{equation}

For $n=3$,
\[
 V_3(y)=(y-1)^3-\tfrac32(y-1)-\tfrac13,\qquad W_3(y)=y+1.
\]
Consequently
\[
 (b+1)V_3(b-1)+b V_3(b)=\tfrac23(b-1)(3b^3-9b^2+8).
\]
The cubic changes sign between $5/2$ and $8/3$ and increases there. Since $V_3$ is positive and increasing from $5/2$ onwards, the root $b_3=2.60791288\ldots$ is admissible.
At this parameter \eqref{eq:constants} gives $K_b^-/K_b=b^3/((b-1)^2(b+1))$.
There is another root in $(1,3/2)$. It fails the positivity test, since $V_3(2)=-5/6$, and \eqref{eq:root} excludes it.
At $b=b_3$ write $x=y-b$ and $z=x+1$. A positive pair is
\[
 h_{\EE}(y)=z^3+3(b-2)z^2,\qquad
 h_{\OO}(y)=x^3+3(b-1)x^2+6(b-1)(b-2)x .
\]
It vanishes at the respective boundaries, and the residuals in $(\LL+3)h$ are zero and $-2(3b^3-9b^2+8)$.

\subsection{Classification}
Call a pair of polynomials admissible at $b$ if it is positive above its respective thresholds, vanishes at the thresholds, and solves $(\LL+\lambda)h=0$ there for some real $\lambda$, with the equation understood on the open phase intervals.

\begin{prop}\label{prop:polys}
An admissible polynomial pair exists exactly at the parameters $b_n$ of Theorem~\ref{thm:both}, with $\lambda=n\ge2$. It is unique up to a positive common factor.
Moreover $b_n$ is the largest real root of
\[
 V_n(b-1)W_n(b)+V_n(b)W_n(b-1)=0 .
\]
\end{prop}
\begin{proof}
By Proposition~\ref{prop:root} and $\alpha(2)=2$ there is a unique $b_n\ge2$ for each integer $n\ge2$.
The displayed polynomial has leading coefficient 2. It vanishes at $b_n$ by \eqref{eq:root}, so $b_n$ is algebraic.
For a larger $b$, Lemma~\ref{lem:zero} gives $\Lambda_b>n$, and another zero would force $\alpha(b)=n$.

At $b_n$ use $h_{\EE}=A+B,\ h_{\OO}=A-B$ with the normalized functions in Proposition~\ref{prop:root}.
They solve the equations and have the required zeros. For $y>b$ they are twice the tilted free descent masses of the two parities in \eqref{eq:stop}. Both are positive, as a jump-free descent and a one-jump descent have positive probability.
Also $h_{\EE}(b)=2$. For $b-1<y<b$, integrate
$(y^{1-n}h_{\EE}(y))'=y^{-n}h_{\OO}(y+1)>0$
from the zero at $b-1$.

Conversely, take half the sum and half the difference of an admissible pair.
Both polynomials are nonzero, since $h_{\EE}(b)>0=h_{\OO}(b)$.
They solve the two scalar equations \eqref{eq:scalar} above $b$, hence as polynomial identities.
Comparison of leading coefficients forces degrees $\lambda$ and $\lambda-2$, so $\lambda=n$ is an integer at least 2.
Subtracting a suitable multiple of the monic solution in each equation would leave a polynomial of lower degree, necessarily zero by the same comparison.
The half-sum is positive on $[b,\infty)$ and thus a positive multiple of $V_n$. Hence $n<\Lambda_b$ by the preceding positivity criterion.
The two absorbing conditions imply \eqref{eq:root} and determine the ratio of the two multiples.
\end{proof}
This completes the proof of Theorem~\ref{thm:both}.

A stronger restriction on the form of the solution singles out $b=2$.
Suppose $h_{\EE}(y)=(y-b+1)^\lambda$ with $\lambda>0$ and impose both generator equations and continuous vanishing at the two thresholds.
Writing $x=y-b>0$, the first equation forces $h_{\OO}(y)=x^{\lambda-1}(x+\lambda(b-1))$.
The second then reads
\[
 (x+2)^\lambda=x^\lambda+\lambda b x^{\lambda-1}
        +\lambda(\lambda-1)b(b-1)x^{\lambda-2}.
\]
The coefficients of $x^{\lambda-1}$ and $x^{\lambda-3}$ at infinity give $b=2$ and $\lambda\in\{1,2\}$, respectively. The $\OO$ boundary excludes 1. Thus the single shifted power forces \eqref{eq:h}, whereas Proposition~\ref{prop:polys} allows more general polynomials.

\section{Removing the largest-point constraint}\label{sec:deletion}
\begin{lem}\label{lem:delete}
With $\kappa=b/(b-1)$ and $0<r<1/\kappa$,
\begin{equation}\label{eq:delete}
 J_b(r)=G_b(r)+r\int_{\kappa r}^1\frac{H_b(u)}{u(u-r)}\dd u.
\end{equation}
\end{lem}
\begin{proof}
Take $q=r/(1-r)$ and separate the configurations in $J_b$ for which $x=p_1>(1+q)/b$.
With $m=1-x$ and $P'$ the normalized remainder, the even positions of the original partition become odd positions in $P'$, and
\[
 B_e(P)-1=m(B_o(P')-1).
\]
For $b>2$, a selected point above $(1+q)/b$ need not exceed $1/2$.
However, a successful odd remainder forces its largest point in the original units to be at most $(m+q)/(b+1)<x$.
Thus a selection satisfying the two conditions is necessarily the unique largest point.
Using \eqref{eq:select} the additional probability is exactly
\[
 \int_0^{1-(1+q)/b} H_b\left(\frac{q}{q+m}\right)\frac{\dd m}{1-m}.
\]
The change $u=q/(q+m)$ proves \eqref{eq:delete}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:remove}]
The critical value was determined in \eqref{eq:critical}.
If $\alpha<1$, substitute $u=rz$ in \eqref{eq:delete}, divide by $r^\alpha$ and dominate by a constant times $z^{\alpha-1}/(z-1)$ on $z\ge\kappa$ using \eqref{eq:both}.
At $\alpha=1$ integrate $K_bu$ directly. The error after multiplication by $r$ is $O_b(r)$ because $u-r\ge u/b$ on the range.
If $\alpha>1$, divide by $r$ and use $bH_b(u)/u^2$ as an integrable majorant.
The limit is $M_b(1)=2/(c\Delta_b(1))$ by \eqref{eq:Mellin}.
The identity $M_b(1)=\E[(B_o-1)^{-1}]$ follows by integrating the indicator over $u\in[1-1/B_o,1]$ with weight $u^{-2}$. There is no atom at $B_o=1$ by \eqref{eq:both}.
\end{proof}

\subsection{The logarithmic term at every integer exponent}
The parameters giving polynomial pairs also mark the appearance of logarithms after removing the first inequality.

\begin{cor}\label{cor:integer}
Suppose $\alpha(b)=n$ is a positive integer, including $b=b_*$ when $n=1$.
With $0<\epsilon\le\epsilon_b$ and $\epsilon<1$,
\begin{equation}\label{eq:full}
 \begin{aligned}
 J_b(r)&=\sum_{j=1}^{n-1}M_b(j)r^j+K_b r^n\log(1/r)+C_{n,b}r^n+O_{b,\epsilon}(r^{n+\epsilon}),\\
 C_{n,b}&=K_b^{-}-K_b\sum_{k=1}^{n-1}\frac{\kappa^k}{k}
            +K_b\frac{\Delta_b''(n)}{2\Delta_b'(n)} .
 \end{aligned}
\end{equation}
Empty sums are zero.
\end{cor}
\begin{proof}
Use the exact decomposition
\[
 \frac{r}{u(u-r)}
 =\sum_{j=1}^{n-1}\frac{r^j}{u^{j+1}}+\frac{r^n}{u^n(u-r)} .
\]
The first terms against $H_b$ give $M_b(j)r^j$ minus the omitted integrals on $(0,\kappa r)$.
Each omitted integral, including its prefactor, is $K_b\kappa^{n-j}r^n/(n-j)+O_b(r^{n+\epsilon})$.
For the last term, integrate $K_bu^n$ to obtain $K_b r^n\log((1-r)/((\kappa-1)r))$.
For the remainder $R(u)=H_b(u)-K_bu^n$, replacing $(u-r)^{-1}$ by $u^{-1}$ and extending to zero costs at most
\[
 O_{b,\epsilon}\left(r^{n+1}\int_{\kappa r}^1 u^{\epsilon-2}\dd u+
           r^n\int_0^{\kappa r}u^{\epsilon-1}\dd u\right)=O_{b,\epsilon}(r^{n+\epsilon}).
\]
Its contribution is therefore $r^nD_{0,b}$ up to this error.
Since $\kappa-1=1/(b-1)$, the two logarithmic constants cancel by \eqref{eq:finite}. Adding $G_b(r)$ proves the result.
\end{proof}

\subsection{Cancellation between consecutive integers}
\begin{proof}[Proof of Theorem~\ref{thm:cancel}]
For $\alpha\in(m,m+1)$ use the kernel decomposition in the proof of Corollary~\ref{cor:integer} with $n=m+1$.
Each term with $1\le j\le m$ loses the integral over $(0,\kappa r)$, which by \eqref{eq:both} contributes
\[
 -\frac{K_b\kappa^{\alpha-j}}{\alpha-j}r^\alpha+O_b(r^{\alpha+\epsilon}).
\]
In the last integral replace $H_b(u)$ by $K_bu^\alpha$. Since $u-r\ge u/b$, the error is bounded by a constant times
\[
 r^{m+1}\int_{\kappa r}^1 u^{\alpha+\epsilon-m-2}\dd u
       =O_{b,\epsilon}(r^{\alpha+\epsilon}).
\]
Put $u=rz$. Extending the resulting integral to infinity costs $O_b(r^{m+1})$ after multiplication by $r^\alpha$. By monotone convergence,
\[
 \int_\kappa^\infty \frac{z^{\alpha-m-1}}{z-1}\dd z
   =\sum_{k=m+1}^\infty\frac{\kappa^{\alpha-k}}{k-\alpha}.
\]
Adding $G_b(r)$ proves \eqref{eq:fractional}, including positivity when $m=0$.

For $m\ge1$ write $x=1-1/b$ and put
\[
 F(x,\lambda)=\sum_{j\ge0}\frac{x^j}{j+1-\lambda},\qquad
 B(b,\lambda)=\frac{W_\lambda(b-1)}{W_\lambda(b)}.
\]
Then
\[
 T(b)=\frac{C(b)}{K_b\kappa^{\alpha-1}}=F(x,\alpha)+B(b,\alpha).
\]
The last equality follows from \eqref{eq:constants}. All functions of $b$ here are real analytic on $(b_m,b_{m+1})$ by \eqref{eq:finite} and local uniform convergence.
At the two endpoints $x$ stays in $(0,1)$. The single singular summand at each end gives limits $-\infty$ and $+\infty$, respectively.

Taking partial derivatives at fixed $\lambda$ and using \eqref{eq:scalar} gives
\[
 \partial_b F=\frac{b+(\lambda-1)F}{b(b-1)},\qquad
 \partial_b B=\frac{(\lambda-1)B}{b(b-1)}-\frac1{b-1}
               +\frac{B W_\lambda(b+1)}{bW_\lambda(b)} .
\]
At $F+B=0$ their sum is strictly positive. Since $\alpha'(b)>0$, it remains to show $F_\lambda+B_\lambda>0$ at each zero along $\lambda=\alpha(b)$.
Here subscripts denote partial derivatives.

Tilt the law of $S$ by $(b+S)^{\lambda-2}/W_\lambda(b)$ and use $\E_*$ for expectation under this law.
Write $R=1-1/(b+S)$, $X=R^{\lambda-2}$ and $t=\lambda-m\in(0,1)$.
By differentiation under the expectation, justified by $R\ge x>0$ and the moments of $S$,
\[
 B=\E_*X,\qquad
 B_\lambda=\E_*[X\log R]+\operatorname{Cov}_*(X,\log(b+S)).
\]
Keeping just the terms $j=m-1,m$ gives
\begin{equation}\label{eq:twoterms}
 F_\lambda\ge x^{m-1}\left(\frac1{t^2}+\frac{x}{(1-t)^2}\right)
 \ge x^{m-1}(1+x^{1/3})^3\ge 8x^m.
\end{equation}
The middle bound minimizes the expression in parentheses over $t$. The last uses $0<x<1$ and the arithmetic and geometric mean inequality.

\emph{The first interval.}
We first check $b_*>5/4$. At $z=1/4$ the density of $S$ up to 1 gives
\[
 zj(z)\le\tfrac14\left(c\log5+\tfrac45(1-c)\right)<\tfrac13
         \le(1-z)j(1+z),
\]
where the last bound is Jensen's inequality. For the strict bound use $\log5<1.61$ and $c<3/5$, the latter following from $\gamma\ge\sum_{j=1}^8 1/j-\log9>0.515$.
Now apply \eqref{eq:critical}. Thus $x>1/5$ on the first interval.

When $1<\lambda<2$, the tilt decreases with $S$. For $Y=\log(1+S/b)$ this gives
$\E_*Y\le\E Y\le\log(1+1/b)$ by the covariance inequality for oppositely monotone functions and Jensen's inequality.
Since $X,Y\ge0$ and $\log R\ge\log x$,
\[
 -B_\lambda\le B(\log\kappa+\E_*Y)
    \le B\log\frac{b+1}{b-1}<\tfrac52 B .
\]
At a zero $B=-F\le 1/t-x/(1-t)$ because only the first summand of $F$ is negative.
By \eqref{eq:twoterms},
\[
 t(F_\lambda+B_\lambda)>
 \frac1t+\frac{t}{5(1-t)^2}+\frac{t}{2(1-t)}-\frac52>0 .
\]
Indeed the function on the right is convex, and its tangent at $1/2$ is $(1+2t)/5$.

\emph{All higher intervals.}
Now $b\ge2$, $\lambda>2$ and the covariance is nonnegative because both functions increase with $S$.
Since $R\ge x$ and $X\le1$, we have
\[
 -B_\lambda\le\E_*[X\log(1/R)]\le
 \min\left(\log\kappa,\frac1{\e(\lambda-2)}\right),
\]
where the second bound maximizes $s\e^{-(\lambda-2)s}$ for $s\ge0$.
If $m\le b+1$, then $F_\lambda\ge8x^m\ge8x^{b+1}\ge1>\log\kappa$.
Indeed $x^b$ increases for $b\ge2$, since $(b\log x)'=1/(b-1)-\log\kappa>0$.

Suppose $m>b+1$. Then $m\ge4$ and $b+2<m+1\le(5/2)(m-2)<\e(\lambda-2)$, so $-B_\lambda<1/(b+2)$.
To get a matching lower bound for $F_\lambda$, start the free process at $b+1$ and take $h=\log((b+2)/(b+1))$.
One or more jumps in each of $n$ successive intervals of length $h$ keep the process above $b$, since $\e^{-h}(b+1)>b$, and restore height at least $b+1$ at every endpoint.
Hence $\Prob_{b+1}(T_b>nh)\ge(b+2)^{-n}$.
The moment bound of Lemma~\ref{lem:zero} and Jensen's inequality $h\ge1/(b+3/2)$ give
\[
 m<\Lambda_b\le\frac{\log(b+2)}h\le(b+3/2)\log(b+2).
\]
By Cauchy--Schwarz,
\[
 \log\kappa=\int_{b-1}^b\frac{\dd u}u
 \le\frac1{\sqrt{b(b-1)}}\le\frac1{b-3/5}.
\]
It follows that
\[
 m\log\kappa<
 \log(b+2)+\frac{21}{10}\frac{\log(b+2)}{b-3/5}
 \le \log(b+2)+\log 8 .
\]
The quotient in the middle decreases for $b\ge2$, and at 2 the second term equals $\log 8$.
Thus \eqref{eq:twoterms} gives $F_\lambda\ge8x^m>1/(b+2)$, as required.

Thus $T'(b)>0$ at every zero. The endpoint signs guarantee existence, and two upward simple crossings would force another zero without positive derivative between them. This proves uniqueness. At each such zero $C'(b)=K_b\kappa^{\alpha-1}T'(b)>0$.
\end{proof}

\subsection{The two kinds of singularity}
The logarithm and the cancellation have a common interpretation.
For $Z=H_b,G_b,J_b$ write $\mathcal M Z=\int_0^1 Z(r)r^{-1-\lambda}\dd r$, initially for $0<\lambda<\min(1,\alpha)$.
With $x,F,B$ as in the preceding proof,
\begin{equation}\label{eq:factor}
 \mathcal M J_b=M_b(\lambda)\kappa^{\lambda-1}
             \bigl(B(b,\lambda)+F(x,\lambda)\bigr).
\end{equation}
Indeed, \eqref{eq:exit} and the decomposition in Section~\ref{sec:renew} give
\[
 M_b(\lambda)=\frac{b^{\lambda-1}}{cV_\lambda(b)(1-P_b(\lambda))},\qquad
 \frac{\mathcal M G_b}{M_b(\lambda)}
   =1-P_b(\lambda)+Q_{\OO}(\lambda)=\kappa^{\lambda-1}B(b,\lambda).
\]
Here $1-P_b$ in the quotient accounts for the direct exit, and the last equality is the signed stopping equation.
For $r\ge x$ the first bound holds automatically, so $J_b=G_b$ there. In \eqref{eq:delete} interchange integrals by positivity and put $r=uz$ to get
\[
 \mathcal M(J_b-G_b)
      = M_b(\lambda)\int_0^x\frac{z^{-\lambda}}{1-z}\dd z
      = M_b(\lambda)\kappa^{\lambda-1}F(x,\lambda).
\]
This proves \eqref{eq:factor}. By \eqref{eq:Mellin}, clearing $W_\lambda(b)$ gives the meromorphic continuation
\[
 \mathcal M J_b=
 \frac{2b^{\lambda-1}}{c}
 \frac{W_\lambda(b-1)+W_\lambda(b)F(x,\lambda)}
      {V_\lambda(b-1)W_\lambda(b)+V_\lambda(b)W_\lambda(b-1)} .
\]
The series for $F$ converges locally uniformly off the positive integers and the denominator is nonzero at $\lambda=0$.

At a noninteger $\alpha$ the simple pole of $M_b$ is removed precisely when $C(b)=0$.
At that parameter the continued value is
\[
 \left.\mathcal M J_b\right|_{\lambda=\alpha}
   =-K_b\kappa^{\alpha-1}\partial_\lambda(B+F)\big|_{\lambda=\alpha}<0
\]
by the proof of Theorem~\ref{thm:cancel}. This value is outside the convergence domain of the original integral.
At $\alpha=n\ge1$ the factor $\kappa^{\lambda-1}(B+F)$ has principal part $1/(n-\lambda)$, producing a double pole with leading coefficient $K_b$. The direct estimates above supply the error bounds without any contour shift for this factorization.

\section{Explicit constants for the linear sieve}\label{sec:two}
\subsection{The return mean at height 2}
Here $b=2$, $\alpha=2$, $I_2=8$ and $Q_{\EE}(2)=Q_{\OO}(2)=2$.
To evaluate $\Delta_2'(2)$ we first combine the two $V$ terms. Put $U(t)=\e^{E(t)}(\e^{-t}+\e^{-2t})$.
Since $E(t)=t-t^2/4+O(t^3)$, one has $U(t)=2-t+O(t^3)$.
For $1<\Re\lambda<3$,
\[
 V_\lambda(1)+V_\lambda(2)=\frac{1}{\Gamma(-\lambda)}
       \int_0^\infty (U(t)-2+t)t^{-1-\lambda}\dd t .
\]
Indeed split at 1 and subtract $2-t$ on $(0,1)$.
The continued integral of the subtractions there is $-2/\lambda+1/(\lambda-1)$, exactly the negative of the integral of $2-t$ on $(1,\infty)$ in the new strip.
The derivative of $1/\Gamma(-\lambda)$ at 2 is $-2$.
An antiderivative of $(U(t)-2+t)/t^3$ is
\[
 -\frac{\e^{-t+E(t)}}{t^2}+\frac{\e^{E(t)}}t+\frac1{t^2}-\frac1t .
\]
Its limits at zero and infinity are $5/4$ and $1/c$.
Thus the derivative of the sum of the $V$ terms at 2 equals $-2(1/c-5/4)$.

For $W$ the derivative at 2 is $\E\log(y+S)$.
By $\psi'(t)=-(1-\e^{-t})\psi(t)/t$ and $(t\psi(t))'=\e^{-t}\psi(t)$,
\[
 \E\log\frac{1+S}{2+S}
 =\int_0^\infty \e^{-t}\psi'(t)\dd t
 =-1+\int_0^\infty \e^{-t}\psi(t)\dd t=c-1 .
\]
The logarithm identity follows by integrating the elementary Laplace representation of $1/(y+S)$ from $y=1$ to 2.
As $V_2(2)=1/2$ and $W_2=1$, \eqref{eq:Delta} and \eqref{eq:derivatives} give
\begin{equation}\label{eq:mu}
 \Delta_2'(2)=-2/c+2+c/2,\qquad
 \mu_2:=\mu(2)=-2\Delta_2'(2)=4/c-4-c .
\end{equation}
Equations~\eqref{eq:constants} and \eqref{eq:finite} now give $K_2=K$, $K_2^-=2K$ and $D_0=-\Delta_2''(2)/(c\Delta_2'(2)^2)$.

\subsection{The linear term for the pure even event}
By \eqref{eq:Mellin}, $M_2(1)=2j(2)/(cj(1))$.
For $y>0$ the one-point Mecke formula gives
\[
 j(y)+yj'(y)=\E\frac{S}{(y+S)^2}
   =\int_0^1\E\left[\frac{1}{(y+S+x)^2}\right]\dd x
   =j(y)-j(y+1).
\]
Use $S=V(1+S')$ in distribution, with $V$ the largest Poisson point and $S'$ independent of $V$.
Given $S'$, the condition $S\le1$ has probability $1/(1+S')$, and on this event the largest normalized part is $1/(1+S')$.
Thus
\[
 j(1)=c,\qquad c\ell_{\rm GD}=\E(1+S')^{-2}=-j'(1)=j(2).
\]
For the classical first-moment integral for the largest part see \cite[Proposition 2.2]{Holst} and \cite[Remark 4.3]{MN}.
Here it gives $M_2(1)=2\ell_{\rm GD}/c$.

As a check independent of differentiating the transform, let $M_i^*=\int \e^t R_i(\dd t)$.
At tilt 1 the phase pairs $(y-1,y-1)$ and $(j(y),-j(y))$ solve $(\LL+1)\phi=0$.
For stopping at exit capped by $T$ the free height is bounded up to $T$ by $2+S'+N_T$ as in Lemma~\ref{lem:zero}. The function $j$ is bounded on both phase intervals.
At time $t$ the free process continued regardless of absorption has marginal law $2\e^{-t}+S$, with all moments uniformly bounded.
Equations~\eqref{eq:exit} and \eqref{eq:both} and almost sure exit give survival probability $O(\e^{-2t})$.
For $p>2$, H\"older bounds the unfinished part of the stopped identity by $O(\e^{(-1+2/p)t})$.
Stopping at exit, the first pair has combined starting mean 4 and exit values 0 and 1. The second has combined starting mean zero.
Hence $M_{\OO}^*=4$ and $j(1)M_{\EE}^*=j(2)M_{\OO}^*$, in agreement with $M_{\EE}^*=2cM_2(1)$.

\begin{proof}[Completion of the proof of Theorem~\ref{thm:tail}]
In \eqref{eq:full} at $n=b=2$, the missing lower interval costs $2Kr^2$, exactly the leading term of $G_2(r)$.
The finite coefficient is therefore $D_0$.
Substituting $r=2v$ gives \eqref{eq:tail}.
The admissible error exponent follows in Appendix~\ref{sec:explicit}.
\end{proof}

For orientation, the three coefficients of $v$, $v^2\log(1/v)$ and $v^2$ in the last line of \eqref{eq:tail} are approximately $4.44790769$, $11.11940963$ and $-10.78394819$.
These values illustrate the exact formulas. No numerical estimate is used in their proof.

\section{The all-position problem}\label{sec:single}
We give a consequence of the same return argument with a single threshold.
In this section $a$ denotes the parameter of Sarajian and Weingartner, independently of the earlier time shift.
Let $\omega$ be Buchstab's function, zero below 1, with $u\omega(u)=1$ on $[1,2]$ and $(u\omega(u))'=\omega(u-1)$ for $u>2$.
Define $\rho_a$ as in \cite[(1)]{SW} by
\begin{equation}\label{eq:rho}
 \rho_a(u)=1-\int_0^{(u-1)/(1+a)}
    \rho_a(v)\,\omega\left(\frac{u-v}{1+av}\right)\frac{\dd v}{1+av}
 \qquad (u\ge0),
\end{equation}
with zero integral when $u\le1$. This defines the function successively on intervals of length one.

\begin{cor}\label{cor:scalar}
For every fixed $a>0$ the rightmost real zero $-\lambda_a$ of $g_a$ is simple and is the only zero on its vertical line.
For some $\delta_a>0$,
\begin{equation}\label{eq:single}
 \rho_a(u)=\frac{(1+au)^{-\lambda_a}}{g_a'(-\lambda_a)}
          \left(1+O_a(u^{-\delta_a})\right)
 \qquad(u\to\infty).
\end{equation}
\end{cor}

Theorem 3 of \cite{SW} gives two-sided bounds for all $a>0$, a relative error of order $O_a(u^{-1-\varepsilon_a})$ for $a\ge1$ with $\varepsilon_a>0$, and the relative exponent $2.03$ at the parameters in their Table 2.
Simplicity at the real zero is included in \cite[Corollary 5]{SW}. The proof of their Lemma 7 allows several poles on the leading line. Once other zeros on that line are excluded, \cite[Lemmas 4 and 5]{SW} would give \eqref{eq:single} by residues. We give a direct renewal proof of both assertions.
Here the point is a positive relative power for each fixed $a$, including $0<a<1$ outside that table.
We obtain no uniform lower bound on $\delta_a$ and do not prove their conjectured $2.03$ for all $0<a\le1$.

\begin{proof}
\emph{Identification of the event.}
Put $y=1/a>0$ and let $U_y(s)$ be the probability that $yu_i\le 1+\sum_{j>i}u_j$ at every position of $u_i=sp_i$.
Its first failure, scanning upwards, is well defined on failure since all points at most $1/y$ pass.
Let $m$ be the total of the successful smaller points.
All points in the remaining nonempty block exceed $(1+m)/y$.
Conversely the largest successful point of the smaller configuration is at most $(1+m)/(y+1)$.
Consequently the split is unique and no further gap condition is needed.

For a finite nonempty block with points above 1 take measure $\prod_j\dd x_j/x_j$ divided by the factorial of the block size, summed over all sizes.
Its total-mass density is $\omega(u)$, since multiplication by the total and selection of one point give $u\omega(u)=1+\int_0^{u-1}\omega(v)\dd v$ for $u>1$.
Scaling the lower cutoff to $(1+m)/y$ gives the density $y\omega(y(s-m)/(1+m))/(1+m)$ at block mass $s-m$.
Apply the multivariate Mecke formula on $(0,T]$ for a bounded range of $s$ below $T$, selecting this block. There are at most $ys$ selected points.
The total densities of the original and remaining processes both contribute $c/T$, so
\[
 1-U_y(s)=\int_0^s U_y(m)y\,\omega\left(\frac{y(s-m)}{1+m}\right)
                         \frac{\dd m}{1+m}.
\]
The equality first holds almost everywhere. The left side is continuous by the no-ties argument of Section~\ref{sec:exits} with coefficient $y$. In $\log(1+s)$ the right side is the convolution of a bounded function with the locally integrable kernel $t\mapsto y\omega(y(\e^t-1))$ on the half-line, hence continuous by translation continuity in local $L^1$. Thus the equality holds everywhere.
With $u=ys,\ v=ym$, \eqref{eq:rho} gives $U_y(s)=\rho_{1/y}(ys)$.

\emph{A single return height.}
Set $d=y+1$, $l=\log(d/y)$ and start scanning at $1/d$ with time $t=\log(dx)$, initial height $d+S'$ and a single exit threshold $y$.
This start misses no test even for $y<1$, since $yp\le y/d<1$ for every omitted point.
The proof of Lemma~\ref{lem:exit} with one phase gives the exit law
\[
 R(\dd(w+l))=cy\,\rho_{1/y}(y(\e^w-1))\dd w .
\]
Indeed the exit position is $(1+s)/y$ and the largest successful point is at most $(1+s)/d$. Take the upper cutoff larger than both $s$ and $(1+s)/y$.

At the first descent to $d$ start a round.
A jump-free interval of length $l$ gives exit. A jump before then puts the process above $d$, and its next descent to $d$ completes a return.
Write $P^{\rm s}(\lambda)$ for the weighted return mass.
By Lemma~\ref{lem:zero} the first-descent and round transforms are finite for real $\lambda<\Lambda_d$.
Stopping $V_\lambda$ at the end of a round gives
\begin{equation}\label{eq:scalarreturn}
 1-P^{\rm s}(\lambda)=\e^{(\lambda-1)l}\frac{V_\lambda(y)}{V_\lambda(d)}
 \qquad(0\le\lambda<\Lambda_d).
\end{equation}
After multiplication by $V_\lambda(d)$ this extends to $\Re\lambda<\Lambda_d$.
At $\lambda_0=\Lambda_y=\lambda_{1/y}<\Lambda_d$, the return mass is 1 and its derivative $\mu^{\rm s}$ is positive and finite.
A single sufficiently early jump at $t$ followed by no jump until return has duration $\log((d+\e^t)/d)$.
This gives a nonzero absolutely continuous component. In particular $|P^{\rm s}(\lambda_0+i\xi)|<1$ for $\xi\ne0$.
Since $V_z(d)$ has no zero in $\Re z<\Lambda_d$ by Section~\ref{sec:zero}, \eqref{eq:scalarreturn} and \eqref{eq:SW} prove the asserted simplicity and uniqueness on the line.

Tilt at $\lambda_0$ and apply Lemma~\ref{lem:renew}.
The initial descent mass is $d^{\lambda_0}/V_{\lambda_0}(d)$ and the exit mass in one round is $\e^{(\lambda_0-1)l}$. Returns take at least $\log(1+1/d)$, and the untilted exit density is nonincreasing after $l$.
Evaluating at $w+l$ gives the leading constant
\[
 \frac{d^{\lambda_0-1}}{cV_{\lambda_0}(d)\mu^{\rm s}}
 =-\frac{y^{\lambda_0-1}}{c\,\partial_\lambda V_{\lambda_0}(y)}
 =\frac1{g_{1/y}'(-\lambda_0)}.
\]
Here the derivatives follow from \eqref{eq:scalarreturn} and \eqref{eq:SW}.
An exponential error in $w=\log(1+au)$ gives \eqref{eq:single}.
\end{proof}

\appendix
\section{An explicit error exponent at the linear threshold}\label{sec:explicit}
Take $b=2$. We give the strip estimate needed for $\epsilon=10^{-11}$ in Theorem~\ref{thm:tail}. Here $P$ is the tilted return probability measure of Section~\ref{sec:renew}.
First put $A(y)=y^2-2y+1/2$ and use a common Lyapunov function in the two phases.

For $y\ge2$ let $H$ be the first time the free process from $y$ descends to 2, with $H=0$ at $y=2$.
In both phases use $V(y)=y^3-12+20A(y)\ge6$. For $r=y-2$,
\[
 (\LL+2.01)V=-12.94+3.52r-2.74r^2-0.99r^3<0\qquad(r\ge0).
\]
Indeed $3.52r-2.74r^2\le3.52^2/(4\cdot2.74)$.
Let $U_n$ be the $n$th jump time and $\sigma=H\wedge t\wedge U_n$.
The stopped generator formula gives
\[
 6\E_y\e^{2.01\sigma}\le \E_y[\e^{2.01\sigma}V(Y_\sigma)]\le V(y).
\]
Sending $n$ and then $t$ to infinity by monotone convergence gives $\E_y\e^{2.01H}\le V(y)/6$.
The initial law integrates $V$.
In a round the initial wait is at most $\log2$ and the height immediately after a first jump is at most 3.
Thus both $H$ and the round length $\tau_2$ have exponential moments of order $2.01$.

Let $P^{(2)}$ be the part of $P$ with exactly two jumps and put $k=\e^t$, $a=\e^{t_1}$, $d=\e^{t_2}$.
For $17/8\le k\le21/8$, the return identity gives $d=2k-2-a$.
The requirements $1<a<2$ and $a<d<(2+a)/2$ give
\[
 a_0=\max(1,(4k-6)/3)<a<k-1.
\]
Indeed the second jump must precede the first possible descent to 2 in phase $\OO$.
Here $d<k$, and in the absence of any further jump the next descent is the return.
The original density including the last jump-free segment is $\e^{-t}\dd t_1\dd t_2$.
Multiplying by $\e^{2t}$ and using $\dd t_1\dd t_2=2k\dd a\dd t/(ad)$ gives
\[
 \frac{\dd P^{(2)}}{\dd t}
   =\frac{k^2}{k-1}\log\frac{2k-2-a_0}{a_0}
   \ \ge\ 4\log(7/6)>0.6.
\]
The ratio in the logarithm increases up to $k=9/4$ and then decreases.
Since $\log(21/17)>0.2$, $P$ dominates density $0.6$ on an interval of length $0.2$.
Writing $\operatorname{sinc}(u)=\sin(u)/u$ with value 1 at zero, we get, for $|\xi|\ge0.0006$,
\[
 1-|\widehat P(i\xi)|\ge0.12(1-|\operatorname{sinc}(0.1\xi)|)
 \ge0.12(0.00006)^2/7>6.17\cdot10^{-11}.
\]
Here $1-|\operatorname{sinc}(u)|\ge\min(u^2,1)/7$ follows from Taylor's bound up to 1, monotonicity on $[1,\pi]$ and $|\operatorname{sinc}(u)|\le1/|u|$ beyond $\pi$.

Use $V(3)=85$ after the first jump and integrate over its waiting time to obtain
\[
 \int\e^{0.01t}P(\dd t)\le\frac{85}6\int_0^{\log2}\e^{1.01u}\dd u<15.
\]
Set $\xi_0=2\cdot10^{-11}$. For $0\le r\le \xi_0$ and $m=2,3$ the bound
$\int t^m\e^{rt}P(\dd t)\le15(m/(\e(0.01-\xi_0)))^m$
gives $1.1\cdot10^5$ and $2.8\cdot10^7$ as upper bounds, respectively.
For clarity, $0.577<\gamma<0.578$ follows by bounding $\gamma$ between $H-12\log 2-1/4096$ and $H-12\log 2$, with $H=\sum_{j=1}^{4096}1/j$. For $\log2$ take the first ten terms of $2\sum_{k\ge0}3^{-2k-1}/(2k+1)$ and bound the tail by a geometric series. The exponential series then gives $1.780<1/c<1.783$.
By \eqref{eq:mu}, $2.5<\mu_2<2.6$, so the tilted first moment is at most $\mu_2+\xi_0(1.1\cdot10^5)<3$.
Moving horizontally to $-r+i\xi$ costs at most $3\xi_0$ in the transform, less than the gap above.
For $0<|\xi|\le0.0006$,
\[
 \int \e^{rt}\frac{\sin(\xi t)}{\xi}P(\dd t)
 \ge\mu_2-\xi^2(2.8\cdot10^7)/6>0.
\]
Finally $\widehat P(-r)>1$ for $0<r\le \xi_0$, and $\left|\widehat P(z)\right|<1$ for $\Re z>0$.
This proves the required strip bound by compactness away from zero at low frequencies and the uniform bound at high frequencies (the horizontal estimate holds in either direction).
The initial descent and exit measures after tilting have moments of order $0.01$ by the same Lyapunov bound.
The smoothing step of Lemma~\ref{lem:renew} gives $\xi_0/2=10^{-11}$.
In \eqref{eq:full} the error estimates retain this exponent at $n=2$.

\section{Cycle occupation at height 3}\label{sec:three}
Keep $b=2$ throughout this appendix, and write $B=B_o$ and $F(v)=H_2(2v)$.
We give a second evaluation of the odd-event constant, independent of the Mellin derivative in Section~\ref{sec:two}.
Subscripts 3 on return variables in this appendix refer to a different height at the same parameter $b=2$.
Use \eqref{eq:h}, extending each component by zero at and below its threshold.
Record continuous descents through 3 only in phase $\EE$.
When starting at $(\EE,3)$ omit time zero.

\subsection{A change of path law}
Start in phase $i$ at height $y>b_i$.
Change the uniform law of $u$, the exponential of minus the waiting time, to the density
\begin{equation}\label{eq:htrans}
 \frac{u^{-2}h_j(1+uy)}{h_i(y)}\ind_{b_i/y<u<1},\qquad j\ne i.
\end{equation}
The state after the jump is $(j,1+uy)$.
For $i=\EE,\OO$ the numerators are respectively $y^2-u^{-2}$ and $y^2$, so both densities integrate to 1.
Under the new law $\Prob^h$ the probability of no jump by time $a$ is $\e^a h_i(y\e^{-a})/h_i(y)$.
Its ratios at successive times give the same residual law from the current height, allowing a restart at a descent inside a segment.
Under the original law send the process to a cemetery state at exit, with $h=0$ there.
Multiplication of the jump likelihood ratios and the last no-jump ratio gives
\begin{equation}\label{eq:path}
 \frac{\dd\Prob^h}{\dd\Prob}\bigg|_t
   =\e^{2t}h_{i_t}(Y_t)/h_i(y).
\end{equation}
Indeed, the product stopped at the $n$th jump bounds the new probability of $n$ jumps by time $t$ by
$\e^{2t}(y+n)^2\Prob(N_t\ge n)/h_i(y)$.
This tends to zero, ruling out explosion and justifying summation over finite paths.
Thus \eqref{eq:path} is a density martingale, valid also at bounded stopping times.

From $(\EE,y)$ let $q$ be the height just before the first jump and $z$ the height just after the second.
Changing variables in \eqref{eq:htrans} gives their joint density
\begin{equation}\label{eq:pair}
 \frac{y}{(y-1)^2}\frac{q+1}{q^2}\dd q\dd z,\qquad
 1<q<y,\quad 3<z<q+2 .
\end{equation}
For $y>3$ the pair is completed before the next recorded descent precisely when $q>3$, up to a null event.
Write $K'$ for the corresponding substochastic operator.
Given $q$, the mean of $z$ is $(q+5)/2$.
For $V(y)=y$,
\[
 \frac{K'V(y)}y\le\frac{(y-3)(y+5)}{2(y-1)^2}\le\frac34 .
\]
For the first inequality integrate $(1-q^{-2})(q+5)/2$ over $(3,y)$ and divide by $(y-1)^2$.
The second reduces to $(y-5)^2+8\ge0$.
Iteration bounds the probability of completing at least $n$ pairs before the descent by $(y/3)(3/4)^n$.
Starting at 3 we first complete one pair, reaching height at most 5.
Each pair takes time
\[
 \log(y/z)+\log(1+1/q)+\log(z/(z-1)).
\]
The last two terms sum to at most $\log3$, and the first terms telescope with the final descent.
Consequently both the cycle duration $\tau_3$ and its jump count have positive exponential moments.
After one pair the conditional probability of a jump-free return is $4z/[3(z-1)^2]$.
In that case the derivative of the duration, including $\log(z/3)$, with respect to $z$ is $-1/(z(z-1))<0$.
The return law $P_3$ thus has a nonzero absolutely continuous component.

Starting at $2+S'$ in phase $\OO$, a single jump takes the process to $\EE$ above 3.
In phase $\EE$ below 3 we first complete a pair. Above 3 apply the geometric bound directly.
Each initial wait is at most $\log(y/b_i)$ from its starting height $y$.
From $(\EE,y)$ above 3 the time to the recorded descent is at most $\log(y/3)+n\log3$ for $n$ completed pairs.
Define
\[
 T_3=\inf\{t>0:i_t=\EE,\ Y_t=3\},\qquad
 \eta_3(C)=\sum_{i\in\{\EE,\OO\}}\E\!\left[h_i(2+S')\Prob^h_{i,2+S'}(T_3\in C)\right].
\]
The geometric bound and the moments of $S'$ give a positive exponential moment for $\eta_3$.
The initial mass is $\mass{\eta_3}=\E[h_{\EE}(2+S')+h_{\OO}(2+S')]=8$ by the first two moments of $S'$.

\subsection{Recovering the renewal measure}
On the original unit interval let
$D=\sup_{i\ {\rm odd}}(2x_i-\sum_{j>i}x_j)$.
For $0<\delta<2$ scan from $\delta/2$ to 1 with $\delta$ in place of 1 in the numerator of the height.
Scaling leaves the initial law and dynamics unchanged. The time horizon is $L=\log(2/\delta)$.
Take an interval $I\subset(1,3)$ with $\inf I>3\e^{-L}$.
The event $D\le\delta,\ S+\delta\in I$ corresponds, summed over initial phases, to survival ending in phase $\EE$ with height in $I$.
Indeed after a descent in $\OO$ to 2 the next point would fail, or the terminal phase would be wrong.
After a descent in $\EE$ to 1 the next jump would land below the $\OO$ threshold, and without another jump the terminal height would be too small.
Conversely survival ensures success at every jump, and the terminal phase fixes the rule at the largest point.

Let $\UU_3=\eta_3*\sum_{j\ge0}P_3^{*j}$.
Every jump into $\EE$ ends above 3. A path starting below 3 with no jumps cannot end in $I$ since $\inf I>3\e^{-L}$.
Hence a contributing path has a last recorded descent at some $t\le L$ with no subsequent jump and terminal height $y=3\e^{t-L}$.
Apply the Markov property at the $n$th recorded descent, require no further jump before $L$, and sum the resulting disjoint events over $n\ge1$.
This avoids treating the last descent before $L$ as a stopping time.
Under $\Prob^h$ the last segment contributes $\e^{L-t}h_{\EE}(y)/4$.
Inverting \eqref{eq:path} contributes $\e^{-2L}/h_{\EE}(y)$, with the initial $h$ already included in $\eta_3$.
Since $\e^{-2L}/4=\delta^2/16$,
\begin{equation}\label{eq:last}
 \Prob(D\le\delta,\ S+\delta\in I)
   =\frac{\delta^2}{16}\int_{3\e^{t-L}\in I}\e^{L-t}\UU_3(\dd t).
\end{equation}
Extend the process to $(0,3]$.
In the extended event $3x_1\le S+\delta<3$, forcing the added interval to be empty.
This multiplies the original probability by $1/3$.
For $y\in I$ we have $y>3\e^{-L}=3\delta/2$, so $s=y-\delta\in(0,3)$.
The extended total has density $c/3$ there, and $D\le\delta$ is equivalent to $B-1\le\delta/s$, of conditional probability $F(\delta/(2y))$.
The two factors $1/3$ cancel, and the left side of \eqref{eq:last} is $c\int_I F(\delta/(2y))\dd y$.
Use $\dd y=y\dd t$ and, for each $t>0$, choose $t<L<t+\log3$ to compare the measures in a neighborhood of $t$. We get
\begin{equation}\label{eq:uid}
 \UU_3(\dd t)=12c\,\e^{2t}F(\e^{-t}/3)\dd t\qquad(t>0).
\end{equation}
The identity retains the density of the total mass. In particular a jump-free descent from an initial height above 3 in phase $\EE$ is already included in the first passage law.
For comparison, a pure even test would allow one point in $(2.39,2.41)$ and remaining total below $0.004$ on $(0,3]$ at $\delta=0.01$.
This event has positive probability and passes all even tests with additive allowance $\delta$, with $2<S+\delta<3$ and the added interval occupied.
The empty-interval argument used here depends on the odd test at the largest point.

\subsection{A second calculation of the mean}
Write $\mu_3=\E^h_{\EE,3}\tau_3$.
Use the cycle occupation measures and their reweighted densities
\[
 \pi_i(I)=\E^h_{\EE,3}\int_0^{\tau_3}\ind_{\{i_t=i,\ Y_t\in I\}}\dd t,\qquad
 d_i(y)\dd y=\frac4{3 h_i(y)}\pi_i(\dd y)\quad(y>b_i).
\]
Thus $\sum_i\mass{\pi_i}=\mu_3$.
From height $Y$ a segment contributes conditional occupation density
$Yh_i(y)/(h_i(Y)y^2)$ for $b_i<y<Y$ before any cutoff at 3, by the no-jump probability.
All $\EE$ segments except the initial one stop at 3 if they get there.
Thus for $1<y<3$ only the initial segment contributes in phase $\EE$, giving $d_{\EE}(y)=1/y^2$.

All $\EE$ segments start at $Y\ge3$ with $Y/h_{\EE}(Y)\le3/4$.
By \eqref{eq:pair} the conditional expectation of $(q+1)/h_{\OO}(q+1)$ for the next $\OO$ segment, counted only if reached, is bounded by
\[
 \frac{Y}{h_{\EE}(Y)}\int_1^Y\frac{q+1}{q^2}\dd q=O(1).
\]
Heights through the $n$th pair are at most $3+2n$, and the probability of reaching it decays geometrically.
Thus $d_i$ have moments of all orders and are bounded near the thresholds.

For smooth test functions $\phi_i$ compactly supported above their thresholds, the transformed generator applied to $\phi_i/h_i$ gives
$(-y\phi_i'+\phi_i+\phi_j(y+1))/h_i$.
Extend the quotients by zero near the thresholds.
Stop the cycle also at time $n$, at jump $n$, or at distance $1/n$ from the current threshold, whichever comes first.
There are almost surely finitely many jumps in a cycle and each segment ends strictly above its threshold.
The test quotients are bounded and the generator terms are absolutely integrable in expectation by the bounds on $d_i$.
Dominated convergence therefore permits removal of the cutoffs.
The initial and terminal states agree, so the expected integral of the generator is zero.
Integrating by parts gives $y d_i'+2d_i=-d_j(y-1)$ on the open phase interval, extending each density by zero below its threshold.
In particular $y^2d_i$ is locally absolutely continuous above its threshold with a right trace there and there is no source at 3.
On the whole line, in distributions,
\begin{equation}\label{eq:bal}
 y d_i'+2d_i+d_j(y-1)=b_i d_i(b_i+)\delta_{b_i}.
\end{equation}
Integrate against a smooth cutoff equal to 1 on $[0,R]$, vanishing above $2R$ and with derivative $O(1/R)$.
Let $R\to\infty$. Both left sides integrate to $\int(d_{\EE}+d_{\OO})$.
The $\EE$ source has mass 1, so $2d_{\OO}(2+)=1$ as well.

This identifies the densities with familiar sieve functions.
Let $U=F_{\rm lin}/(2\e^\gamma)$ and $L_0=f_{\rm lin}/(2\e^\gamma)$ for the linear sieve functions of \cite[Theorem 2.10, (2.5)]{LS}.
Then $U(y)=1/y$ for $1\le y\le3$, $L_0(y)=0$ up to 2, and
$(yU)'=L_0(y-1)$ for $y>3$, $(yL_0)'=U(y-1)$ for $y>2$.
Differentiate on the open intervals.
The pair $-U',L_0'$ satisfies the same equations as $d_{\EE},d_{\OO}$ with the same initial data, including $L_0'(2+)=1/2$.
Successive integration on intervals of length one proves equality almost everywhere.
Here $-U'$ and $L_0'$ are ordinary derivatives on the respective phase intervals, extended by zero below them.

The same functions occur directly in Iwaniec \cite[p.~189, (6.1)--(6.2)]{Iwaniec}.
At sieve dimension $\varkappa=1$ and $\beta=2$, his initial values are
$y^2Q^+(y)=1/2$ up to 3 and $y^2Q^-(y)=1$ up to 2.
His continuation equations give
\[
 d_{\EE}(y)=2Q^+(y)\quad(y>1),\qquad d_{\OO}(y)=2Q^-(y)\quad(y>2)
\]
almost everywhere. Indeed the first equality holds up to 3 by the initial segment, and the second starts with $d_{\OO}(2+)=1/2$. The delayed equations then agree successively. These equalities on the open phase intervals give a cycle occupation interpretation of the classical functions. Our zero extensions below the thresholds serve only in \eqref{eq:bal}.

Let $A_0,H_0$ be the Laplace transforms of $d_{\EE}+d_{\OO},d_{\EE}-d_{\OO}$.
Transforming \eqref{eq:bal} gives
\[
 -t A_0'+(1+\e^{-t})A_0=\e^{-t}+\e^{-2t},\qquad
 -t H_0'+(1-\e^{-t})H_0=\e^{-t}-\e^{-2t}.
\]
The bounded solutions are
\[
 A_0=c^{-1}t^2\psi(t)+\e^{-t}-t,\qquad
 H_0=\e^{-t}+t-c/\psi(t).
\]
Substitution verifies the equations.
Since $(E(t)-\log t)'=-\e^{-t}/t$, we have $E(t)=\log t+\gamma+O(\e^{-t}/t)$ for $t\ge1$, proving boundedness.
The homogeneous solutions are multiples of $t^2\psi(t)$ and $1/\psi(t)$, respectively, each growing linearly at infinity.
Thus boundedness gives uniqueness.
By the definition of occupation,
\[
 \frac43\mu_3=A_0''(0)+2A_0'(0)+\frac{A_0(0)+H_0(0)}2
            =2/c-2-c/2.
\]
Use \eqref{eq:uid} in Lemma~\ref{lem:renew} with $\eta=\eta_3,\ P=P_3,\ Q=\delta_0,\ \nu_0=0$.
For some $\epsilon>0$ this gives
\[
 F(v)=\frac6{c\mu_3}v^2+O(v^{2+\epsilon}),\qquad
 \mu_3=\frac32(1/c-1-c/4).
\]
This recovers the first line of \eqref{eq:tail} with a qualitative power saving.

\subsection{The relation between the two return states}
From $(\EE,2)$ use \eqref{eq:path} at $\tau_2\wedge n$, restricted to returns by time $n$.
Both endpoint values of $h$ are 1.
Send $n\to\infty$. Since $\mass P=1$, the transformed first positive return time to this state has exactly law $P$ from Section~\ref{sec:renew}.
The path must first complete a pair of jumps, landing in $\EE$ above 3, and must visit $(\EE,3)$ before returning to $(\EE,2)$.
From $(\EE,3)$ the probability of descending to 2 without a jump is
\[
 p=\e^{\log(3/2)}h_{\EE}(2)/h_{\EE}(3)=3/8 .
\]
If a jump intervenes, a return to $(\EE,3)$ must precede the visit to $(\EE,2)$.
Let $m_{23},m_{32}$ be the mean passage times in the indicated directions between the two $\EE$ states.
The strong Markov property and $\mu_2<\infty$ imply that both are finite and $m_{23}+m_{32}=\mu_2$.
Write $d$ for the mean time from 3 to the earlier of a visit to 2 and a positive return to 3, always in $\EE$.
Then $m_{32}=d+(1-p)m_{32}$ and $\mu_3=d+p m_{23}$.
Consequently $\mu_3=3\mu_2/8$. No independence between the cycle duration and the visit to 2 is assumed.

\section{First failure and the single-rule comparison}\label{sec:failure}
For this comparison put $b=2$, $B=B_o$, $F(v)=H_2(2v)$, $f(w)=H_2(\e^{-w})$ and $g(w)=G_2(\e^{-w})$.
Use $s=\e^w-1$ and $u_i=sp_i$. We recall the block density calculation in Section~\ref{sec:single}, now keeping track of parity.
For nonempty finite configurations with all points greater than 1, give configurations of size $k$ the measure $\prod_{j=1}^k\dd x_j/x_j$ divided by $k!$.
Let $\omega(y)$ be the total-mass density and $a(y)$ the density for odd sizes minus that for positive even sizes.
Both vanish below 1. Multiplying the density by the sum of the point sizes and singling out one point gives
\[
 y\omega(y)=1+\int_0^{y-1}\omega(u)\dd u,\qquad
 ya(y)=1-\int_0^{y-1}a(u)\dd u\qquad(y>1).
\]
Thus $\omega$ is Buchstab's function and $a(y)=\rho(y-1)/y$ for $y>1$, with $\rho$ the ordinary Dickman function.
Indeed $1-\int_0^x a(u)\dd u$ satisfies Dickman's initial condition and delay equation.
These kernels are $\omega_1$ and $-\omega_{-1}$ in \cite[(2.1)]{TW}. Compare also the scalar convolution in \cite[(5.6)]{TW}.
With the normalization in Section~\ref{sec:three}, the sieve equations give $U+L_0=\omega$ and $U-L_0=a$ for $y>1$ by the same successive integration.

Set $Z_{b,\pm}(w)=b(\omega\pm a)(b(\e^w-1))/2$ for the two test coefficients $b=1,2$.
The plus sign counts odd sizes and the minus sign positive even sizes.
We have the half-line convolution equations
\begin{equation}\label{eq:fail}
 1-f=Z_{2,+}*g+Z_{1,-}*f,\qquad
 1-g=Z_{2,-}*g+Z_{1,+}*f .
\end{equation}

At fixed total $s$, find the first failure scanning upwards.
This is well-defined if any test fails, since points at most $1/2$ all pass.
Let $r$ be the mass of the successful smaller configuration.
If the failed test is $bp>1+r$, all remaining large points exceed $(1+r)/b$.
For the reverse construction separation is immediate when $b=1$.
When $b=2$, the largest point of the successful smaller configuration passes at least the weak test and so is at most $(1+r)/2$.

Take any bounded interval of positive totals and $T$ larger than its upper endpoint.
In the process on $(0,T]$, expand over the set of large points by multivariate Mecke \cite[(1.9)--(1.10)]{Last}, dividing the ordered distinct $k$-tuples by $k!$.
Each failed configuration has a unique such set and $k\le2s$.
The total densities for the remainder and the original configuration are both $c/T$ on their respective ranges.
Success of the remainder already enforces separation, so there is no extra empty-interval probability.
The density for the mass $s-r$ of the large points is
$b(\omega\pm a)(b(s-r)/(1+r))/(2(1+r))$.
Use $\dd\log(1+r)$ as integration element.
For a strong start and odd $k$ the failed test is strong and the remainder starts weak. For even $k$ these two roles are reversed.
Interchange the roles for a weak start.
Comparison of total densities gives \eqref{eq:fail} almost everywhere.
Local integrability of the kernels and continuity and boundedness of $f,g$ make the convolutions continuous, giving equality everywhere.

\subsection{An exact interval}
For $s\le1/2$ we have $f=1$, and for $s\le1$ we have $g=1$.
For $1/2<s\le3/2$ the first equation has no even contribution and only one point in the odd term. The arguments of $g$ lie in its constant range.
Thus
\[
 f(\log(1+s))=1-\int_{\log(3/2)}^{\log(1+s)}
                     \frac{\dd u}{\e^u-1}=1-\log\frac{3s}{1+s}.
\]
Equivalently $F(v)=1-\log(3-6v)$ for $1/5\le v\le1/3$.
As a check, the terms of $B$ for $i\ge3$ are at most $1+2/i\le5/3$.
Only the largest point matters in this range, with cutoff $z=1/(3-6v)>1/2$.
The largest-point decomposition gives
$\Prob(x_1/S>z\mid S\le1)=\int_0^{1/z-1}(1+u)^{-1}\dd u=-\log z$.

\subsection{Intersection and union}
Let $\mathcal F_w,\mathcal G_w$ be the events defining $f(w),g(w)$ on the same partition.
The intersection is the all-position event of Section~\ref{sec:single} with coefficient 2, because either test sequence imposes the strong test on the positions where the other sequence imposes a weak test.
Thus
\[
 \Prob(\mathcal F_w\cap\mathcal G_w)
 =\rho_{1/2}(2(\e^w-1))
 \sim C_{1/2}\e^{-\lambda_{1/2}w}.
\]
The values $\lambda_{1/2}=2.46206\ldots$ and $C_{1/2}=3.7815\ldots$ are quoted from \cite[Theorem 3, (2) and Table 2]{SW}.
The all-weak probability is $\rho_1(\e^w-1)\sim\e^{-w}/(1-c)$.
To see the smaller order of this intersection independently of numerical zero locations, apply Lemma~\ref{lem:exit} with a single phase and threshold 2, starting at $1/2$.
The exit time is the free initial descent $T_2$ from $2+S'$.
The same no-further-point factor and change of scale give
\[
 \Prob(T_2\in\dd w)=2c\,\rho_{1/2}(2(\e^w-1))\dd w .
\]
By \eqref{eq:average} and \eqref{eq:stop}, $\E\e^{2T_2}=8$.
Hence $\int_0^\infty\e^{2w}\rho_{1/2}(2(\e^w-1))\dd w=4/c$.
Integrating the $2.01$ moment of Appendix~\ref{sec:explicit} over $[w-1,w]$ and using monotonicity shows that the intersection has probability $O(\e^{-2.01w})$.

Theorem~\ref{thm:tail} and inclusion--exclusion give the union estimate, while the sharper scalar estimate gives the conditional asymptotic. Explicitly,
\[
 \Prob(\mathcal F_w\cup\mathcal G_w)=3K\e^{-2w}+O(\e^{-(2+\epsilon)w}),\qquad
 \Prob(\mathcal G_w\mid\mathcal F_w)
 \sim \frac{C_{1/2}}{K}\e^{-(\lambda_{1/2}-2)w},
\]
with $\epsilon=10^{-11}$.
Thus conditioning on either alternating rule leaves a vanishing probability of passing the other.

\end{document}